\documentclass[11pt]{article}
\usepackage[paperwidth=595bp,paperheight=842bp,left=69bp,right=69bp,top=68bp,bottom=68bp,headheight=15pt,headsep=19pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,booktabs,tikz,hyperref}
\definecolor{clay}{HTML}{A5491B}
\definecolor{ocean}{HTML}{325FA1}
\definecolor{rulecol}{HTML}{ABBFC0}

\pdftrailerid{}
\definecolor{sea}{HTML}{05665E}
\definecolor{ink}{HTML}{182B36}
\definecolor{mute}{HTML}{42616C}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={Odd cycle complements in CAT(0) spaces},pdfauthor={Mack Grenfell},pdfsubject={Sharp distance bounds, equality and stability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\bal}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\poly}{\mathcal H_m}
\newcommand{\smhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\begin{document}\color{ink}
\thispagestyle{plain}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Odd cycle complements in CAT(0) spaces\par}
\vspace{5pt}
{\color{sea}\large The sharp distance bound, equality and stability\par}
\vspace{6pt}
{\sffamily Mack Grenfell\hfill{\color{mute}\small 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent
\begingroup\small\textbf{Abstract.}
For a cyclic list of $2m+1$ points in a CAT(0) space, $m\ge2$, we bound
the sum of nonconsecutive distances by a sharp multiple of twice the
maximum mean distance under independent sampling from a common law.
This proves the geometric part of Tomar's odd-cycle complement conjecture.
A moment estimate on edge triples and a comparison at one extreme vertex
prove his balanced-split conjecture. Nonconstant equality cases have two
constant blocks and a singleton. We find the exact stability law at small
deficit and describe nearly worst lists across the transition to four
sites. On at most three sites we give the full law for $m\ge5$.
Lean proofs cover the nonnegative split, CAT(0) bound, equality and exact
stability on fixed blocks of sizes $m,m,1$. The tensor rank consequence is
conditional on the spectral and matrix multiplication inputs of
Section~\ref{sec:spectral}.\par\endgroup
\section{The sharp inequality}
\begingroup\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
Let $m\ge2$, $n=2m+1$, and index a list $x$ in a metric space by $\mathbb Z/n$. Write $d_{ij}=d(x_i,x_j)$ and set
\[
 S=\sum_i d_{i,i+1},\qquad D=\sum_{i<j}d_{ij},\qquad E=D-S.
\]
Thus $E$ counts every edge of $\overline{C_n}$ once. For a probability vector $\lambda$ on the indices define
\[
 Q_d(\lambda)=2\sum_{i,j}\lambda_i\lambda_jd_{ij},\qquad
 C(d)=\max_\lambda Q_d(\lambda),\qquad
 L_m=\frac{(m-1)(2m+3)^2}{4(m+1)} .
\]
Put $\mu=(m+1)/(2m+3)$ and $\nu=1/(2m+3)$. Let $\lambda^{(k)}$ have value $\nu$ at index $k$ and $\mu/m$ at every other index.

\begin{theorem}\label{th:main}
For every list in a CAT(0) space there is an index $k$ such that
\begin{equation}\label{eq:bound}
      E\le L_m Q_d(\lambda^{(k)})\le L_m C(d).
\end{equation}
If $C(d)=s>0$, equality $E=L_m s$ holds precisely when, after a cyclic shift, the list consists of $m$ copies of $A$, $m$ copies of $B$ and one $Z$, with
\begin{equation}\label{eq:triangle}
 d(A,B)=a=\frac{(2m+1)(2m+3)}{4(m+1)^2}s,\qquad
 d(A,Z)=d(B,Z)=b=\frac{2m+3}{4(m+1)}s .
\end{equation}
At equality exactly the measures with class masses $\mu,\mu,\nu$ maximize $Q_d$. The plane suffices for attainment.
\end{theorem}

\endgroup
\begin{figure}[!h]
\centering
\begin{tikzpicture}[x=.93pt,y=.93pt,line cap=round,
    every node/.style={inner sep=1pt,font=\small}]
\foreach \i in {0,...,10}{
  \coordinate (p\i) at ({82+48*cos(90-360*\i/11)},{57+48*sin(90-360*\i/11)});
}
\foreach \i in {0,...,10}{
  \foreach \j in {0,...,10}{
    \pgfmathtruncatemacro{\gap}{\j-\i}
    \ifnum\gap>1\ifnum\gap<10
       \draw[ocean!41,line width=.52pt] (p\i)--(p\j);
    \fi\fi
  }
}
\draw[mute,densely dashed,line width=.55pt] (p0) \foreach \i in {1,...,10}{--(p\i)} --cycle;
\foreach \i in {0,...,10}{
  \ifnum\i=0\def\col{clay}\else\ifnum\i<6\def\col{sea}\else\def\col{ocean}\fi\fi
  \filldraw[fill=\col,draw=white,line width=.6pt] (p\i) circle (3pt);
  \node[text=\col,font=\footnotesize] at
  ({82+59*cos(90-360*\i/11)},{57+59*sin(90-360*\i/11)}) {\ifnum\i=0 $Z$\else $\i$\fi};
}
\draw[rulecol,->,line width=.8pt] (168,57)--(202,57);
\coordinate (A) at (238,39);
\coordinate (B) at (418,39);
\coordinate (Z) at (328,{39+90*sqrt(23)/11});
\fill[sea!4] (A)--(Z)--(B)--cycle;
\draw[ink,line width=.95pt] (A)--node[above=2pt]{$b$}(Z)
     --node[above=2pt]{$b$}(B)--node[below=2pt]{$a$}(A);
\foreach \site/\col in {A/sea,B/ocean,Z/clay}{
 \filldraw[draw=white,fill=\col,line width=.6pt] (\site) circle (3.5pt);
}
\node[below=6pt,text=sea,align=center] at (A) {$A$\\[-1pt]\footnotesize $1$ to $5$};
\node[below=6pt,text=ocean,align=center] at (B) {$B$\\[-1pt]\footnotesize $6$ to $10$};
\node[above=5pt,text=clay] at (Z) {$Z$};
\end{tikzpicture}
\caption{For eleven labels, the 44 chords give $E$. At equality $a/b=11/6$.}
\label{fig:eq}
\end{figure}

In particular $E<L_m C(d)$ for injective lists and for nonconstant
lists on a line. A list with $C(d)=0$ is constant. Repetitions count
with multiplicity.

\smhead{What happens near equality?}
Normalize $C(d)=1$. For deficits $\delta=L_m-E$ with
$m\delta\le10^{-4}$ and $64(m^2-1)\delta\le1$,
the largest entrywise error after the best cyclic shift of the
equality array has sharp bound
\[
              \sqrt{\frac{m+1}{m-1}\,\delta}+\frac{\delta}{m-1}.
\]
The sharp example deforms the triangle. How long this formula stays
sharp depends on what the list is allowed to do. For a deficit budget
$t$, take the worst error among lists with $\delta\le t$. The table
gives the endpoint of the initial formula as $m$ grows, with
$\lambda_*=(9-2\sqrt6)^2/64$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Allowed lists & Endpoint & What changes there\\\midrule
All CAT(0) lists & $t_m\sim\lambda_*/m^2$ & Four sites improve the limiting bound\\
At most three sites & $g_m\sim1/(4m)$ & The error jumps as block sizes change\\
Fixed blocks of sizes $m,m,1$ & $t_0\to1/4$ & Two sites coincide\\
\bottomrule
\end{tabular}
\end{center}
Theorem~\ref{th:stability} gives the transition for unrestricted lists.
Theorem~\ref{th:shape} shows which vertex moves. To first order it is
the end of one long block next to the singleton.

\smhead{Source of the problem.}
Tomar \cite[pp.~55--57, Conjectures 10.3 and 10.6]{tomar} proposed
the constant and the polygon strategy. His Lemma~8.9 and
Proposition~8.10 identify the optimal three-class grouping and his
Theorems~8.6 and~8.12 prove the geometric estimate for all Ptolemaic
pseudometrics when $2\le m\le7$. Anand \cite[Theorems~1.1 and~1.2]{anand}
had already settled the pentagon bound. Wang, Cao, Li and Gao
\cite[Theorems~11, 13 and Proposition~18]{wang} treat ordinary odd
cycles, including rigidity. At five vertices, $i\mapsto2i$ identifies
the cycle with its complement, and their alternating classes give
exactly the two constant blocks in \eqref{eq:triangle}. For larger
sizes the graphs differ.

Combining the all-pairs perimeter bound
of Dumitrescu \cite[Theorems~2 and~5]{dumitrescu} with uniform sampling, as
in Tomar's Proposition~8.11(b), leaves a gap of $(m-1)/(2m(m+1))$ in the
normalized estimate. We close that gap, classify equality and
determine its stability.

\smhead{How to read the proof.}
Sections~\ref{sec:collapse}--\ref{sec:radial} prove the finite
balanced-split result. The estimates stated in Tomar's (27) follow
in Sections~\ref{sec:collapse} and~\ref{sec:anglelocal}. The
CAT(0) transfer and equality are in Section~\ref{sec:equality}.
Sections~\ref{sec:stability} and~\ref{sec:transition} address stability.
Section~\ref{sec:sites} solves the three-site problem for $m\ge5$
with arbitrary orders and multiplicities.
Section~\ref{sec:sharp} gives sharp tests when a split is prescribed.
The last two sections specify the external inputs and the scope of
formal verification.

\smhead{The score.}
We seek a vertex with
\[
 F_k=m^2 S-D-(m-1)R_k\ge0,\qquad R_k=\sum_j d_{kj}.
\]
Indeed direct expansion gives Tomar's identities
\begin{equation}\label{eq:score}
 F_k=m^2\big[L_m Q_d(\lambda^{(k)})-E\big],\qquad
 \sum_k F_k=nm^2 S-(4m-1)D.
\end{equation}
For a planar polygon, averaging already works outside the class
\begin{equation}\label{eq:hard}
            \poly=\{nm^2 S<(4m-1)D\}.
\end{equation}
Inside $\poly$ the inequality says the polygon spends little of its length turning on short index intervals. We quantify this using a distribution on pairs of edges with density $1-T_i\cdot T_j$, where $T_i$ is the unit tangent. A related distribution on triples detects transverse variation. Together these estimates give a long projection relative to the width. A cut at the median projected vertex selects the far block. Increasing coefficients let us estimate a whole path up to a deepest vertex, wherever that vertex falls in the block.

\section{Balanced collapse in finite form}\label{sec:collapse}

A planar list is in \emph{boundary order} if every open half-plane picks out a cyclic interval, allowing the whole list and the empty interval. This includes convex polygons with repeated vertices and the traversal of a segment in both directions. In particular every linear projection has two monotone arcs between a minimum and a maximum. Indeed a strict reversal on either arc would give a level between the reversed values with disconnected upper set. Consequently the variation of a projection equals twice its range.

Write a split in cyclic order as
\[
       f_1,\ldots,f_m,\quad u=q_0,q_1,\ldots,q_m=v .
\]
The first list is the far block, and the second is the cap. Set $U(p)=|p-u|$, $V(p)=|p-v|$, $H=U-V$, and $\beta=(m-1)/m$. Put $I=\{j:H(f_j)\le0\}$ and $J=\{1,\ldots,m\}\setminus I$. The tie convention matters when vertices coincide. On the $i$th far edge, $1\le i<m$, let $\ell_i=|f_{i+1}-f_i|$, $\Delta U_i=U(f_{i+1})-U(f_i)$, and likewise for $V,H$. Use $a=i$, $b=m-i$, $w_i=ab$ in formulas confined to that edge. Define
\begin{align}
 C_{\rm far}&=m^2\left(V(f_1)+\sum_i\ell_i+U(f_m)\right)
       -m\sum_j (U(f_j)+V(f_j))-\sum_{j<k}|f_j-f_k|,\notag\\
 \bal&= C_{\rm far}-\beta\sum_{j\in I,k\in J}|H(f_j)-H(f_k)|,\label{eq:bal}\\
 G_i&=(m^2-w_i)\ell_i+m(a\Delta U_i-b\Delta V_i)
                    -\beta w_i|\Delta H_i|,\qquad \G=\sum_iG_i .\label{eq:gain}
\end{align}
Here $C_{\rm far}$ is unrelated to the normalization $C(d)$. We prove a stronger form of the balanced-split conjecture.

\begin{theorem}\label{th:split}
Every boundary-ordered planar list in $\poly$ has a split with
\begin{equation}\label{eq:positive}
             \G\ge\frac1{100}\sum_{i=1}^{m-1} w_i\ell_i .
\end{equation} For every split one has
\begin{equation}\label{eq:chain}
   \max(F_u,F_v)\ \ge\ \frac{|I|}{m}F_u+\frac{|J|}{m}F_v\
                  \ge\ \bal\ \ge\ \G .
\end{equation}
The finite quantity $\bal$ agrees with Tomar's $E_{\rm bal}$.
\end{theorem}
Here $F_u$ denotes the score of the specified occurrence $q_0$ and likewise $F_v$ that of $q_m$. We prove the inequalities first. The split will be constructed in Sections~\ref{sec:concentration} and~\ref{sec:radial}.

\begin{lemma}\label{lem:collapse}
Let $F_e^j$ be the score of $e=u,v$ after replacing all far vertices by $f_j$. Put $Q_j=F_u^j$ for $j\in I$ and $Q_j=F_v^j$ for $j\in J$. Then
\begin{equation}\label{eq:mixture}
 \frac{|I|}{m}F_u+\frac{|J|}{m}F_v=\bal+\frac1m\sum_j Q_j .
\end{equation}
For $j\in I$ one has
\begin{equation}\label{eq:cap}
       Q_j\ge \sum_{i=0}^{m-1}\frac{i^2(m-i)^2}{2m^2}|q_i-q_{i+1}|.
\end{equation}
For $j\in J$ the same estimate holds with the cap in reverse order.
\end{lemma}

\begin{proof}
Averaging a collapse cancels all mixed cap--far terms, leaving $F_e-m^{-1}\sum_j F_e^j=C_{\rm far}$. Moreover $D_j=F_u^j-F_v^j$ is a constant independent of $j$ minus $m(m-1)H(f_j)$. Passing from the selected $Q_j$ to the fixed mixture adds $m^{-2}\sum_{j\in I,k\in J}(D_k-D_j)$ to the average. This gives \eqref{eq:mixture}.

Take $j\in I$, write $f=f_j$, $r=|f-v|\ge |f-u|$, and clip the second distance at $r$ by setting $B(x)=\max(r,|x-f|)$. Direct expansion gives
\[
 Q_j=m^2\left(\sum_{i=0}^{m-1}|q_i-q_{i+1}|+r\right)
   -m\sum_{h=1}^m(|q_h-u|+|q_h-f|)
   -\sum_{1\le h<k\le m}|q_h-q_k|.
\]
Bound the last sum by path lengths and replace $|q_h-f|$ by $B(q_h)$. On the edge from $x=q_i$ to $y=q_{i+1}$ let $L=|x-y|$, $p=|y-u|-|x-u|$ and $q=B(x)-B(y)$. Since $B(v)=r$, telescoping leaves the lower bound
\[
             (m^2-i(m-i))L-m\big((m-i)p+i q\big)
\]
per edge. We have $p_+^2+q_+^2\le L^2$, where $t_+=\max(t,0)$. Only the case $p,q>0$ needs proof. Move $y$ along $[u,y]$ to $y'$ at distance $|x-u|$ from $u$. Then $B(y')\le B(y)$ by convexity and $B(u)=r$, so $q\le |x-y'|$. Expansion about $u$ gives $|x-y'|^2+p^2\le |x-y|^2$. Thus Cauchy--Schwarz bounds $(m-i)p+i q$ by $\sqrt{m^2-2w_i}\,L$, now writing $w_i=i(m-i)$ also at $i=0$. The difference of the squares of $m^2-w_i$ and $m\sqrt{m^2-2w_i}$ is $w_i^2$, and their sum is at most $2m^2$. This proves \eqref{eq:cap}. Reverse the cap for the other case.
\end{proof}

Every far edge is traversed by $w_i$ unordered pairs and by at most that many pairs from $I\times J$. The triangle inequality for distances and for the increments of $H$ therefore yields
\begin{equation}\label{eq:loss}
 \bal-\G\ \ge\ \beta\left(\sum_i w_i|\Delta H_i|
                       -\sum_{j\in I,k\in J}|H(f_j)-H(f_k)|\right)\ \ge\ 0 .
\end{equation}
Together with the lemma this proves \eqref{eq:chain}. Neither this comparison nor the collapse calculation requires an angle or a choice of orientation of an intersecting quadrilateral.

\smhead{The line integral.}
Parametrize unoriented lines by a unit normal $(\cos\theta,\sin\theta)$ with $0\le\theta<\pi$ and signed offset $t$, with measure $\dd t\dd\theta$. Lines separating two points have measure twice their distance. Give the distinguished cap vertex mass $m$ and the others mass one, for total mass $3m$. Almost every line cutting the polygon crosses two boundary edges, including multiplicity for a degenerate segment. The contribution to $2F_e$ is therefore $2m^2-h(3m-h)=(h-m)(h-2m)$ for mass $h$ on one side. Lines missing the polygon contribute zero. The same computation applies after any collapse since repeating one far vertex preserves boundary order.

Lines separating no far pair make zero contribution to the difference between the original score and its collapse average. If only the far block is split and $j$ far vertices are on the side without the cap, the collapsed contribution vanishes, leaving $(m-j)(2m-j)$. If both blocks split, the far mass on one side changes from $j$ to a random variable in $\{0,m\}$ of mean $j$. The variance is $j(m-j)$, so the difference is $-j(m-j)$. Lines through vertices have measure zero. These are precisely Tomar's two integrands, proving $C_{\rm far}=I_{\rm Tomar}/2$. The penalty in \eqref{eq:bal} agrees term by term with his because $H\le0$ on $I$ and $H>0$ on $J$.

\section{Concentration of the edge directions}\label{sec:concentration}

Scale $S$ to one, possible in $\poly$. For this section only, use $\ell_j$ for the length of the $j$th edge of the entire cycle. Write $x_{j+1}-x_j=\ell_j T_j$, choosing any unit $T_j$ when $\ell_j=0$. Use the probability law $\mathbb P(j)=\ell_j$. Its mean direction vanishes. The second moment
\[
       M_0=\E TT^\top
\]
has trace one. Its eigenvalues are $1-\eta,\eta$ with $0\le\eta\le1/2$. The next estimate uses only the closed path and the strict inequality defining $\poly$.

\begin{lemma}\label{lem:moment}
For a polygon in $\poly$,
\begin{equation}\label{eq:moment}
 d_0:=\det M_0=\eta(1-\eta)
    < h_m:=\frac{2(2m-1)}{8m^2-2m+1}.
\end{equation}
\end{lemma}

\begin{proof}
For two indices let $s_{ij}$ be their shorter cyclic separation and put
\[
 K_{ij}=1-T_i\cdot T_j,\quad
 w_{ij}=\ell_i\ell_j K_{ij},\quad
 \delta_{ij}=n/2-s_{ij}.
\]
The nonnegative array $w$ has both marginals equal to $\ell$. For any path of $k\le m$ successive edges let $L$ denote its length and $l$ the distance between its endpoints. The complementary path gives $L+l\le1$. Hence
\[
         L-l\ \ge\ L^2-l^2=\sum_{i,j\text{ in the path}}w_{ij}.
\]
Sum over all starts and $1\le k\le m$. Each unordered chord occurs once, including the sides. Two distinct edges of separation $s$ occur together in $\sum_{k=s+1}^m(k-s)=(m-s)(m+1-s)/2$ paths. The diagonal has zero weight. Since $\delta^2=(m-s)(m+1-s)+1/4$, this gives
\begin{equation}\label{eq:pair}
    \E_w\delta^2\le n^2/4-2D
      <\frac{n(2m-1)}{4(4m-1)} .
\end{equation}

We now use three independent indices with law $\ell$. Weight their joint law by the nonnegative density $K_{ij}K_{jk}K_{ki}$. Integrating out $k$ leaves $K_{ij}B_{ij}$, where
\[
              B_{ij}=1+T_i^\top M_0 T_j .
\]
The total mass is $\E_w B=1-\tr M_0^3=3d_0$. On a circle the three shorter separations sum to at most $n$, by comparison with the three successive gaps. Thus $\delta_{ij}+\delta_{jk}+\delta_{ki}\ge n/2$. Integration and symmetry yield
\begin{equation}\label{eq:triple}
                   \E_w\delta B\ge nd_0/2 .
\end{equation}
Finally
\[
          \E_w B^2\le 1-2\tr M_0^3+\tr M_0^4=2d_0(1+d_0).
\]
Indeed, on expanding $(1-T_i\cdot T_j)(1+T_i^\top M_0 T_j)^2$, the discarded term is minus the squared norm of $\E[T\otimes M_0^{1/2}T\otimes M_0^{1/2}T]$. The other terms follow from independence and zero mean. If $d_0>0$, Cauchy--Schwarz applied to \eqref{eq:triple}, followed by \eqref{eq:pair}, gives $n(4m-1)d_0<2(2m-1)(1+d_0)$. This is \eqref{eq:moment}. The case $d_0=0$ is immediate.
\end{proof}

\subsection{The median split}

Take principal axes with $T=(t,b)$, so that $\E b^2=\eta$ and $\E tb=0$. Translate the coordinate ranges to $[0,M]$ and $[0,W]$. The total variation identity gives
\begin{equation}\label{eq:span}
 U_0:=2M=\E|t|\ge 1-\eta,\qquad V_0:=2W=\E|b|\le\sqrt\eta,
 \qquad U_0^2+V_0^2\le1 .
\end{equation}
In particular $M>0$. Choose the sign of the first coordinate so that its median $c$ is at most $M/2$. Select the $m$ largest first coordinates as a consecutive block, choosing ties at its ends. Indeed the vertices strictly above $c$ form an interval of length at most $m$ and those at or above $c$ a containing interval of length at least $m+1$. Any rightmost vertex $z$ is in the selected block. Its depth beyond the cut and its distance to the nearer horizontal support are
\[
 X=M-c\ge M/2,\qquad d_*=\min(y_z,W-y_z).
\]
Both cap endpoints have first coordinate at most $c$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,
    every node/.style={inner sep=1pt,font=\small}]
\foreach \i/\angle in {0/268,1/295,2/331,3/4,4/39,5/70,6/105,7/135,8/164,9/203,10/231}{
  \coordinate (P\i) at ({192+165*cos(\angle)},{70+49*sin(\angle)});
}
\coordinate (cross) at (P0 |- P6);
\coordinate (upper) at (P3 |- P6);
\coordinate (base) at (P3 |- P0);
\fill[sea!5] (P0) rectangle (upper);
\draw[rulecol,densely dashed,line width=.5pt]
  (17,0 |- P0)--(400,0 |- P0) (17,0 |- P6)--(400,0 |- P6);
\draw[mute,dashed,line width=.6pt] (P0) ++(0,-7)--(cross)--++(0,13);
\draw[ink,line width=1pt] (P0)--(P1) (P5)--(P6);
\draw[sea,line width=1.55pt] (P1)--(P2)--(P3)--(P4)--(P5);
\draw[clay,line width=1.55pt] (P6)--(P7)--(P8)--(P9)--(P10)--(P0);
\foreach \i in {0,...,10}{
  \ifnum\i=0\def\col{clay}\else\ifnum\i<6\def\col{sea}\else\def\col{clay}\fi\fi
  \filldraw[fill=\col,draw=white,line width=.6pt] (P\i) circle (2.7pt);
}
\draw[rulecol,densely dashed] (P3)++(0,4)--(upper)--++(0,13);
\draw[mute,|-|,line width=.6pt] (cross)++(0,13)--node[above=3pt]{$X$}(upper |- 0,130.33);
\draw[mute,|-|,line width=.6pt] (400,0 |- P0)--node[right=4pt]{$W$}(400,0 |- P6);
\draw[mute,|-|,line width=.6pt] (378,0 |- P3)--node[right=4pt]{$d_*$}(378,0 |- P6);
\node[below left=3pt,text=mute] at (P0) {$c$};
\node[below right=3pt,text=clay] at (P0) {$v$};
\node[above=4pt,text=clay] at (P6) {$u$};
\node[right=4pt,text=sea] at (P3) {$z$};
\node[below=4pt,text=sea] at (P1) {$f_1$};
\node[above=3pt,text=sea] at (P5) {$f_5$};
\node[text=clay,font=\sffamily\small] at (98,70) {cap};
\node[text=sea,font=\sffamily\small] at (258,70) {far block};
\end{tikzpicture}
\caption{A schematic median cut for eleven vertices. The cap has
endpoints $u,v$. The peak $z$ lies $X$ beyond
the cut and $d_*$ below the nearer horizontal support.}
\label{fig:cut}
\end{figure}

We record a summation principle. On the part of the block leading to $z$, suppose $K_i$ are nonnegative and nondecreasing and $G_i\ge K_i g_i$. If every suffix ending at $z$ satisfies $\sum_{i=j}^{k-1}g_i\ge0$, where $z=f_k$, then
\begin{equation}\label{eq:abel}
 \sum_{i=1}^{k-1}G_i\ge\sum_{j=1}^{k-1}(K_j-K_{j-1})
                         \sum_{i=j}^{k-1}g_i\ge0,\qquad K_0=0.
\end{equation}
The other part is treated in reverse order with $u,v$ interchanged. This leaves \eqref{eq:gain} unchanged under $i\leftrightarrow m-i$. Either part may be empty.

\section{A single estimate for every block size}\label{sec:radial}

The useful comparison is between distances to the two cap endpoints.
On a path towards the peak, $H$ decreases. We first control its
\emph{total} decrease from any starting point, then use the order on the
boundary to pass from this information to the weighted edge sum.
Write
\begin{equation}\label{eq:r}
 \Lambda_m=2+\frac{1}{m(m-1)},\quad
 A_m=\frac{m+1}{m-1},\quad
 r_m=1-\frac{A_m}{\Lambda_m}=\frac{m^2-3m+1}{2m^2-2m+1}.
\end{equation}
In particular $r_2=-1/5$, and $r_m$ increases from $1/13$ to $1/2$
for $m\ge3$.

\begin{lemma}[Radial test]\label{lem:radial}
Consider a split of a boundary-ordered planar list.
Put the far vertices to the right of a vertical cut and $u,v$ to its
left, allowing ties. Suppose all these points lie in a strip of
vertical width $W$. Let $z$ be a far vertex of greatest depth $X>0$
beyond the cut. If $r_m\le\rho<1$ and
\begin{equation}\label{eq:clip}
       |z-u'|-\rho |z-v'|\ge |u'-v'|
\end{equation}
for all ordered pairs $u',v'$ on the cut in the strip, then
\begin{equation}\label{eq:gainsharp}
 \bal\ \ge\ \G\ \ge\ \Lambda_m(\rho-r_m)\sum_{i=1}^{m-1} w_i\ell_i .
\end{equation}
\end{lemma}

\begin{proof}
Two diagonals joining alternate members of a cyclically ordered
quadruple intersect. Otherwise a strict separating line for the two
segments would contradict boundary order. This also works for
repeated points. On any far edge $p=f_i$ to $q=f_{i+1}$ the diagonals
$[p,u]$ and $[q,v]$ thus give $\Delta H_i\le0$.

\smhead{Comparison with the peak.}
For every far vertex $p$ we claim that
\begin{equation}\label{eq:drop}
             H(p)-H(z)\le (1-\rho)|p-z|.
\end{equation}
Moving $u$ along $[u,z]$ and $v$ along $[v,p]$ until they reach the
cut can only increase the left side, by the triangle inequality.
Use $U,V$ for the distances to these new sites temporarily, and let
$L$ be their separation. Ptolemy gives
\[
 U(p)V(z)-V(p)U(z)\le L|p-z|.
\]
If $V(z)\ge U(z)$, subtract $(U(z)-V(z))V(z)$ after adding
$(U(z)-V(z))V(p)$ to the left expression. The result is
\[
 V(z)(H(p)-H(z))\le (L+V(z)-U(z))|p-z|.
\]
If $U(z)\ge V(z)$, use $U(p)$ in place of $V(p)$ in this calculation,
with $U(z)$ as multiplier, to get the coefficient $L+U(z)-V(z)$.
In the second case apply \eqref{eq:clip} to the reversed pair.
This proves \eqref{eq:drop} in both cases.

\smhead{How fast can a distance decrease?}
Consider first the path $f_1,\ldots,z$. For $m\ge3$, \eqref{eq:clip}
applied to the ends of the cut, nearer end first, gives
\[
 W\le(1-\rho)\sqrt{X^2+W^2/4},\qquad X\ge \tfrac{\sqrt7}3 W ,
\]
since $\rho\ge1/13$. We show that on every edge of this path
\begin{equation}\label{eq:slow}
          \Delta U_i,\ \Delta V_i \ \ge\ -3\ell_i/4 .
\end{equation}
Take $w=u$ or $v$. We can assume $p\ne q,w$. It suffices to bound
the projection of the unit vector towards $w$ from $p$ onto the
direction of $[p,q]$, since the norm lies above its tangent plane.
Suppose this projection is positive. The segments $[q,w]$ and
$[p,z]$ meet, by the order $p,q,z,w$ (the case $q=z$ is immediate).
Positive projection excludes $p\in[q,w]$, so the meeting point
differs from $p$ and $z\ne p$. Its direction from $p$ is a
normalized nonnegative combination of the directions towards $q$
and $w$. Thus projection onto the direction towards $z$ is at least
as large, by the triangle inequality.
For $W>0$ and $t$ the depth of $p$, the angle between $p w$ and $p z$ is at least
\[
 \arctan(t/W)+\arctan((X-t)/W)\ \ge\ \arctan(X/W).
\]
Indeed the horizontal offsets are respectively $\le-t$ and $X-t$
and the absolute vertical offsets are at most $W$. The cosine is
at most $3/4$. When $W=0$ the two nonzero directions are opposite,
excluding a positive projection.

\smhead{A linear comparison.}
Set $g=\Lambda_m(\rho-r_m)$, $w_i^*=\max_{j\le i}w_j$
and $K_i=\Lambda_m w_i^*$. We claim
\begin{equation}\label{eq:compare}
 G_i-g w_i\ell_i\ \ge\
             K_i\big((1-\rho)\ell_i+\Delta H_i\big).
\end{equation}
For $m=2$ this is an identity since $\Delta H_i\le0$.
For $m\ge3$, discard zero edges and put $x=\Delta U_i/\ell_i$,
$y=\Delta V_i/\ell_i$. The comparison is affine on the triangle
$-3/4\le x\le y\le1$. It suffices to check $(1,1)$, $(-3/4,-3/4)$
and $(-1,1)$, since the remaining corner lies on the segment from
$(-1,1)$ to $(1,1)$.
At $(-1,1)$ it follows from $\Lambda_m(1+r_m)=1+2\beta$ and
$w_i^*\ge w_i$. On the diagonal the required lower bound for
$G_i/\ell_i$ is at most $A_m w_i^*$ since $g\ge0$.
At $(1,1)$ the gain per unit length is $i(m+i)$, which dominates
$A_m w_j$ for every $j\le i$ since $(m+j)/(m-j)\ge A_m$.
At $(-3/4,-3/4)$, writing $b=m-i\ge1$, it is
\[
                 m^2/4+mb/2+b^2\ \ge\ A_m m^2/4 .
\]
This proves \eqref{eq:compare}.

On each suffix ending at $z$, the sum in parentheses in
\eqref{eq:compare} is nonnegative by \eqref{eq:drop} and the path
bound on $|p-z|$. Apply \eqref{eq:abel} with the nondecreasing
coefficients $K_i$. Reversing the remaining path and exchanging $u,v$
gives the other half of \eqref{eq:gainsharp}.
\end{proof}

\subsection{Height of the peak}\label{sec:height}

We check \eqref{eq:clip} with $\rho=r_m+1/200$ for the median construction.
For $m\ge3$ it suffices to prove
\begin{equation}\label{eq:radial}
 \sqrt{X^2+d_*^2}\ \ge\ W+(r_m+1/200)\sqrt{X^2+(W-d_*)^2}.
\end{equation}
Indeed, fix $v'$ and minimize $|z-u'|-|u'-v'|$. On either side
of $v'$ the minimum occurs at an end, by the triangle inequality.
With $u'$ fixed there, $-|u'-v'|-(r_m+1/200)|z-v'|$ is concave
in $v'$, so we may take $v'$ at an end as well. For distinct ends
the smaller result has $u'$ at the nearer end.

\begin{lemma}\label{lem:height}
In the median construction, \eqref{eq:radial} holds for $m\ge3$.
For $m=2$ one has $X\ge77W/100$.
\end{lemma}
\begin{proof}
Retain the unit perimeter convention. For $m=2$ the determinant
estimate gives $\eta<293/1000$. For a unit direction $(t,b)$,
\[
   135 |t|\ge89+200 |b|-289b^2 .
\]
The difference of the squares, with $x=|b|$, is
$(1-x)(17x-8)^2(289x+161)$. Average and use
$V_0\le\sqrt\eta<542/1000$ to get $U_0\ge(77/50)V_0$.
Now $X\ge U_0/4$ and $W=V_0/2$.

For $m\ge3$, put $r=r_m$, $\lambda=(20+17r)/7$ and $c_0=(5+r)/8$.
The determinant estimate gives
\begin{equation}\label{eq:eta}
    \eta<\frac{15}{30m-8},\qquad r+\lambda\eta\le c_0 .
\end{equation}
For the first inequality substitute the proposed upper bound in
$\eta(1-\eta)\ge h_m$ to check it lies above the smaller root of the
equality. The numerator after clearing positive denominators is
$60m^2-76m-217>0$. For the second comparison the corresponding
numerator for $c_0-r-15\lambda/(30m-8)$ is
$315j^3+486j^2-647j+26>0$, with $j=m-3$ a nonnegative integer.

Choose a path between $z$ and the more distant vertical extreme on
a monotone horizontal arc. Orient the coordinates, changing signs
if necessary, so that the path has nonnegative horizontal increments
and net vertical rise $W-d_*$. These changes preserve
$\E t=\E tb=0$ and $\E b^2=\eta$. Write $\sigma=1$ if $t\ge0$ and
$-1$ otherwise. The total of all positive vertical increments is $W$.
Those on the chosen path account for at least $W-d_*$. Hence
\begin{equation}\label{eq:tilt}
                \E(\sigma b_+)\ge W-2d_*=:J .
\end{equation}

To bound the nearer radius from below, take its component in the
unit direction $(40,9)/41$. We will use $1+2J$ to bound the farther
radius from above. The coefficients of $t$ and $tb$ below can be
chosen freely, since both have mean zero. We choose them affine in
$r$ so that only the two endpoints of its range need to be checked.
\begin{align}
 \frac{40}{41}|t|-\frac{73}{41}|b|
 -2\left(r+\frac9{41}\right)\sigma b_+
 +\left(\frac1{10}+\frac r5\right)t
 +\left(\frac14+r\right)tb+\lambda b^2\ \ge\ c_0+\tfrac1{160} .\label{eq:directional}
\end{align}
Average and use \eqref{eq:eta} and \eqref{eq:tilt}. This gives
\[
 \frac{40}{41}U_0+\frac9{41}(V_0-2J)
      \ge 2V_0+r(1+2J)+\tfrac1{160}.
\]
The left side is at most $\sqrt{U_0^2+(V_0-2J)^2}$.
By \eqref{eq:span}, $1+2J\ge\sqrt{U_0^2+(V_0+2J)^2}$.
Also $2J\le V_0$ and $V_0^2\le\eta<3/16$, so
$U_0^2+(V_0+2J)^2\le1+3V_0^2\le25/16$.
Hence the extra $1/160$ allows us to increase the coefficient of
this latter radius from $r$ to $r+1/200$.
Substitute $V_0-2J=4d_*$ and $V_0+2J=4(W-d_*)$ and divide by four.
This proves \eqref{eq:radial} at $X=U_0/4$. Increasing $X$ preserves
the inequality since $d_*\le W-d_*$ and $r+1/200<1$.

\smhead{Check of \eqref{eq:directional}.}
By affinity take just $r=1/13,1/2$. Write
$t=\sigma(1-y^2)/(1+y^2)$, $b=\omega\,2y/(1+y^2)$
with $0\le y\le1$ and $\sigma,\omega\in\{-1,1\}$. Put
\[
 A=\frac{40}{41}+\sigma\left(\frac1{10}+\frac r5\right),\quad
 D'=\sigma\omega\left(\frac14+r\right),\quad
 Q=\frac{73}{41}+\sigma(1+\omega)\left(r+\frac9{41}\right).
\]
Put $c_1=c_0+1/160$. After multiplication by $(1+y^2)^2$,
the difference is the quartic
$P=a+by+ey^2+fy^3+gy^4$ with coefficients
\[
 (a,b,e,f,g)=(A-c_1,\,2(D'-Q),\,4\lambda-2c_1,\,-2(D'+Q),\,-A-c_1).
\]
Let $y_0=1/4$ for $\sigma=1$ and $y_0=1/5$ for $\sigma=-1$.
Direct substitution in the eight choices gives
\[
 \begin{gathered}
 a>0,\qquad 4a\big(e+\min(f,0)y_0+gy_0^2\big)-b^2>1/50,\\
 P'(y_0)>1/5,\qquad P'''(y_0)<-2,\qquad P(1)>1/10.
 \end{gathered}
\]
Since $g<0$, the first two inequalities give a positive quadratic
lower bound up to $y_0$. Thereafter $P'''<0$, so $P'$ is concave and
starts positive. Thus $P$ takes its minimum on $[y_0,1]$ at an endpoint.
\end{proof}

\smhead{The pentagon constant.}
For use also in Section~\ref{sec:sharp}, put
\begin{equation}\label{eq:k2}
 r=\frac{1+\sqrt{201}}{100},\qquad
 s=\sqrt{1-r^2},\qquad q=\frac{rs}{1+r},\qquad
 K_2=\frac{s}{1+2r}.
\end{equation}
Then $50r^2=1+r$, $q^2+r^2=1/25$, $(s+q)K_2=1-r$ and
$3/4<K_2<19/25$. For two points $u',v'$ on the cut, let $a,b$
denote their absolute height differences from $z$. If $X\ge K_2W$,
Cauchy--Schwarz gives
\[
 |z-u'|+\tfrac15|z-v'|\ge(s+q)X+r(a+b)
             \ge (1-r)W+r|u'-v'|\ge |u'-v'|.
\]

\begin{proof}[Conclusion of Theorem~\ref{th:split}]
For $m=2$, $X\ge77W/100$ allows the same Cauchy--Schwarz test
with the rational bounds
\[
 |z-u'|+\tfrac{39}{200}|z-v'|
       \ge (.988+.124)X+.15(a+b)\ge |u'-v'|.
\]
Here $.988^2+.15^2\le1$ and $.124^2+.15^2\le(39/200)^2$.
Thus \eqref{eq:clip} holds with $\rho=r_m+1/200$ in every size,
by Lemma~\ref{lem:height}. The median peak has $X>0$, so
Lemma~\ref{lem:radial} and $\Lambda_m\ge2$ give \eqref{eq:positive}.
\end{proof}

\section{The local angle estimate}\label{sec:anglelocal}

We give the integral form of the local calculation to relate the finite split to Tomar's Remark~10.5. On a nonconstant edge let $T$ denote its unit tangent and $P,Q$ the radial unit vectors from $u,v$ at a running point. Undefined directions at individual coincidences can be omitted. The functions $U,V,H$ are Lipschitz on the edge. In particular,
\[
       |\Delta H|\le\int |(P-Q)\cdot T|\dd l .
\]
Thus $G_i$ is bounded below by the integral of
\begin{equation}\label{eq:inside}
     m^2-w_i+m(aP-bQ)\cdot T-\beta w_i|(P-Q)\cdot T| .
\end{equation}
It is essential here to choose the sign inside the projection before estimating its norm.

\begin{lemma}\label{lem:sixty}
If the cap chord subtends an angle at most $\pi/3$ along a far edge wherever both radial vectors are defined, then $G_i\ge0$.
\end{lemma}
\begin{proof}
Increase $\beta$ to one in the penalty. For $(P-Q)\cdot T\ge0$ the vector paired with $T$ is $a^2P-b^2Q$, with norm at most $a^2+b^2\le m^2-w_i$. In the other sign it is $A P-B Q$ with $A=a^2+2ab$, $B=b^2+2ab$. Directly
\[
       (m^2-w_i)^2-|A P-B Q|^2=AB(2P\cdot Q-1)\ge0.
\]
Cauchy--Schwarz proves the result. A constant edge contributes zero.
\end{proof}

The integral gives the second inequality of Tomar's (27). Indeed let $s=\sin(\angle(P,Q)/2)$. Then $m|aP-bQ|\le m^2-2w_i(1-s^2)$ by squaring, and $|P-Q|=2s$. Hence
\[
    G_i\ge w_i\int(1-2s^2-2\beta s)\dd l
        \ge w_i\int(1-(2+2\beta)s)\dd l .
\]
Use \eqref{eq:chain} and $2+2\beta=(4m-2)/m$. The first integrand appeared in our preliminary note \cite{input}. The sharper result in Lemma~\ref{lem:sixty} uses the local sign calculation from the same project. Section~\ref{sec:sharp} determines the exact threshold.

\section{Transfer and equality}\label{sec:equality}

\begin{proof}[Proof of Theorem~\ref{th:main}]
First consider a planar list in boundary order. If it lies outside $\poly$, \eqref{eq:score} gives a nonnegative score by summation. Otherwise Theorem~\ref{th:split} gives a nonnegative score at one of the two selected cap endpoints.

For a list in a CAT(0) space, Reshetnyak's majorization theorem in the polygonal form of \cite[Proposition 10.4]{tomar} gives a boundary-ordered planar majorant with distances $d'_{ij}\ge d_{ij}$ and the same side lengths. Equivalently one may majorize the closed path of successive geodesic segments by a planar convex boundary and mark the corresponding sites. The boundary map into the space is nonexpanding. For every $k$,
\begin{equation}\label{eq:majorant}
 F_k(d)-F_k(d')=\sum_{i<j}
 (1+(m-1)\mathbf1_{\{k\in\{i,j\}\}})(d'_{ij}-d_{ij})\ge0 .
\end{equation}
This proves \eqref{eq:bound}, including its specified probability vector.

Suppose now $E=L_m s$ and $C(d)=s>0$. Every $F_k(d)\le0$ by \eqref{eq:score}. Some $F_k(d')\ge0$, so equality in \eqref{eq:majorant} forces \emph{every} distance to be unchanged. We can work with the planar majorant. Testing the uniform probability gives $D\le n^2s/4$, so
\[
 (4m-1)D-nm^2S=nm^2 E-(nm^2-4m+1)D
           \ge\frac{n(m-1)}{4(m+1)}s>0 .
\]
Use the split of Theorem~\ref{th:split}. By \eqref{eq:chain} and \eqref{eq:mixture} all $Q_j$ vanish and $\bal=\G=0$. If both $I,J$ are nonempty, \eqref{eq:cap} in the two orientations makes every cap edge vanish. Then $u=v$, contradicting $J\ne\varnothing$. Hence only one class occurs, and all cap vertices except the chosen endpoint coincide.

The cross sum in \eqref{eq:loss} is now empty. Consequently every $\Delta H_i=0$. Each gain is at least
\[
      (m^2-w_i-m|2i-m|)\ell_i=j(m+j)\ell_i,\qquad
      j=\min(i,m-i),
\]
by the two distance inequalities. Since the sum is zero, all far vertices coincide. A cyclic shift gives two constant blocks of $m$ and a singleton.

Let $a$ be the distance between the large blocks and $b,b'$ their distances to the singleton. Then
\[
  E=(m^2-1)a+(m-1)(b+b')=L_m Q(\mu,\mu,\nu),
   \quad Q(X,Y,Z)=4(aXY+bXZ+b'YZ).
\]
Every class-mass triple is realized by a probability vector, so $(\mu,\mu,\nu)$ is an interior maximum of $Q$ on the simplex. Varying the first two coordinates in opposite directions gives $b=b'$. Varying the first and third then gives $\mu a=(2\mu-\nu)b$. The common potential, or direct substitution, gives $s=4\mu b$. These are precisely \eqref{eq:triangle}.

Conversely those values give the exact identity
\begin{equation}\label{eq:deficit}
            s-Q(X,Y,Z)=a(X-Y)^2+(4b-a)(Z-\nu)^2,
            \qquad X+Y+Z=1 .
\end{equation}
Both coefficients are positive. This proves sufficiency and the assertion about all maximizing measures. Since $0<a<2b$, a nondegenerate isosceles triangle realizes these distances. The proof concerns the three-point distance table and does not require its hull in the original space to be a Euclidean triangle.
\end{proof}

\section{Exact stability near equality}\label{sec:stability}

For the rest of the stability argument normalize $C(d)=1$. Denote the
distances in \eqref{eq:triangle} at this scale by
\[
 a_*=1-\frac1{4(m+1)^2},\qquad b_*=\frac1{4\mu}.
\]
Write $d^{*,k}$ for the corresponding array with singleton $k$.
All rotations are allowed, but the cyclic labelling is kept. Define
\[
 \delta=L_m-E,\qquad
 \Delta=\min_k\max_{i,j}|d_{ij}-d^{*,k}_{ij}|,\qquad
 M_m(t)=\sup_{\delta\le t}\Delta\quad(t\ge0),
\]
where the supremum runs over all normalized CAT(0) lists. Two equal
masses give $d_{ij}\le1$, so $\Delta\le1$.

\begin{theorem}[Stability and its transition]\label{th:stability}
Set
\[
 c_m'=\sqrt{\frac{m+1}{m-1}},\qquad B_m(t)=c_m'\sqrt t+\frac{t}{m-1},
 \qquad \kappa=\frac4{9-2\sqrt6},\qquad \lambda_*=\frac1{4\kappa^2}.
\]
For every $m\ge2$ we have
\begin{equation}\label{eq:exact}
 M_m(t)=B_m(t)\quad\text{for}\quad 0\le t\le T_m:=\min\left\{\frac{10^{-4}}m,\frac{1}{64(m^2-1)}\right\}.
\end{equation}
Define $t_m=\sup\{T\ge0:M_m(t)=B_m(t)\text{ for all }t\in[0,T]\}$.
Then
\begin{equation}\label{eq:endpoint}
                         m^2t_m\longrightarrow\lambda_* .
\end{equation}
More generally, as $m\to\infty$, $t>0$ and $mt\to0$,
\begin{equation}\label{eq:modulus}
 M_m(t)=\max_{0\le z\le t}
       \left\{c_m'\sqrt{t-z}+\kappa m z\right\}+o(mt).
\end{equation}
In particular, if $m^2t\to\lambda<\infty$, then
\begin{equation}\label{eq:phi}
 m M_m(t)\ \longrightarrow\ \Phi(\lambda)=
 \begin{cases}
    \sqrt\lambda,&0\le\lambda\le\lambda_*,\\
    \kappa\lambda+1/(4\kappa),&\lambda\ge\lambda_*.
 \end{cases}
\end{equation}
If $m^2t\to\infty$ and $mt\to0$, then $M_m(t)\sim\kappa mt$.
All the sharp lower bounds here require at most four planar sites.
For arbitrary sequences $t\ge0$ with $m\to\infty$, one has
$M_m(t)\to0$ exactly when $mt\to0$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,
    every node/.style={font=\footnotesize,inner sep=2pt}]
\pgfmathsetmacro{\slope}{4/(9-2*sqrt(6))}
\pgfmathsetmacro{\cut}{1/(4*\slope*\slope)}
\pgfmathsetmacro{\join}{sqrt(\cut)}
\draw[rulecol,line width=.55pt,->] (0,0)--(343,0) node[right,text=mute] {$\lambda$};
\draw[rulecol,line width=.55pt,->] (0,0)--(0,128) node[above,text=mute] {$\Phi(\lambda)$};
\draw[rulecol,dashed] ({180*\cut},0) -- ({180*\cut},{60*\join});
\draw[rulecol,densely dashed] (0,60)--(180,60)--(180,0);
\node[left,text=mute] at (0,60) {$1$};
\node[below,text=mute] at (180,0) {$1$};
\node[below left,text=mute] at (0,0) {$0$};
\node[below,text=clay] at ({180*\cut},0) {$\lambda_*$};
\draw[mute,dashed,line width=.8pt,domain=\join:1.35,samples=36]
 plot ({180*\x*\x},{60*\x});
\draw[sea,line width=1.7pt,domain=0:\join,samples=26]
 plot ({180*\x*\x},{60*\x});
\draw[clay,line width=1.7pt] ({180*\cut},{60*\join})--({180*1.8225},{60*(\slope*1.8225+1/(4*\slope))});
\filldraw[fill=clay,draw=white,line width=.6pt] ({180*\cut},{60*\join}) circle (2.7pt);
\node[above left=2pt,text=clay] at (299,{60*(\slope*299/180+1/(4*\slope))}) {$\kappa\lambda+1/(4\kappa)$};
\node[below=4pt,text=mute] at (298,77) {$\sqrt{\lambda}$};
\draw[sea!75,line width=.55pt] (24,23)--(24,65)--(50,65);
\node[right=2pt,text=sea,font=\sffamily\footnotesize] at (50,65) {three sites};
\end{tikzpicture}
\caption{The limit on the scale $\lambda=m^2t$. At $\lambda_*$
the linear branch is tangent to the square root. The dashed continuation
is what the three-site deformation alone would give.}
\label{fig:profile}
\end{figure}

There are two ways to lose in the main inequality. With the correct
singleton $k$, one can use a suboptimal probability distribution or
have positive score $F_k$. The first loss allows a triangle to change
shape. The second allows a block to separate. The main point in
\eqref{eq:endpoint} is that the first mechanism is \emph{exactly}
optimal up to the indicated scale. A limiting estimate with an
unspecified small error would not imply this.

\subsection{Locating both long blocks}

For any set used as a distance argument take the uniform average over
its indices, independently for repeated arguments. We use the same
convention for potentials. For consecutive arcs $A,\{k\},B$ with
$|A|=|B|=m$, put
\[
 \begin{gathered}
 a=d(A,B),\quad b=d(A,k),\quad c=d(B,k),\quad
 h_A=d(A,A),\quad h_B=d(B,B),\quad h=\max(h_A,h_B),\\
 \ell=\lambda^{(k)},\quad p=d\ell,\quad
 g=1-Q_d(\ell),\qquad z=F_k(d)/m^2,\quad s=\nu/\mu=1/(m+1).
 \end{gathered}
\]
Here $\ell$ is a probability vector. The choice of $k$ determines
the arcs up to reversal.

The identity $\delta=z+L_m g$ follows from \eqref{eq:score}.
For any nonnegative vector $w$ define
\[
 N(w)=\Big(\sum_i w_i\Big)^2-2w^\top d w\ge0,\qquad q_j=1-2p_j .
\]
For $e_B$ the uniform probability on $B$, we have, for $t\ge-\mu$,
\[
        N(\ell+t e_B)=g+2tq_B+(1-2h_B)t^2\ge0 .
\]
In particular, if $\sqrt g\le\nu$, then $|q_j|\le\sqrt g$ for
every index, by using $w=\ell\pm\sqrt g\,e_j$ with the point mass
$e_j$ (both infinitesimal signs when $g=0$). The same bound holds
for class averages. Taking $t=-\mu$ eliminates $B$ entirely.
Expanding the remaining two classes, and similarly eliminating the
singleton, gives
\begin{align}
 b-b_*&=-\frac{m+1}2(h_A-h_B)+\frac{q_B}{2\nu}-\frac g{4\mu\nu},
       \label{eq:shortmass}\\
 a-a_*&=-\frac{h_A+h_B}2+\frac{\nu q_k}{2\mu^2}-\frac g{4\mu^2}.
       \label{eq:longmass}
\end{align}
The formula for $c$ interchanges the long arcs.
Only nonnegative masses were tested. In particular no assumption
of negative type on $d$ has been made.

\begin{lemma}[Localization]\label{lem:local}
If $m\delta\le10^{-4}$ one can choose the arcs so that
\begin{equation}\label{eq:budget}
       \delta=z+L_m g,\qquad z,g\ge0,\qquad h\le4z.
\end{equation}
Along any sequence with $m\delta\to0$, the majorant distances and
the original distances both differ from $d^{*,k}$ by $o(1)$ uniformly
over the indices.
\end{lemma}

\begin{proof}
Use a planar majorant $d'$ as in \eqref{eq:majorant}, with the
original side lengths. For every $j$,
$F_j(d')\le F_j(d)\le m^2\delta$. We first find a short far block
$A$. Throughout this proof diameters refer to $d'$.

\smhead{One short block.}
For $2\le m<128$, uniform sampling gives $D\le n^2/4$, and as in
the equality argument
\[
 (4m-1)D(d')-nm^2S\ge \frac{n(m-1)}{4(m+1)}-nm^2\delta>0 .
\]
Thus we can use the median split with \eqref{eq:positive}.

For $m\ge128$, we can obtain a stronger bound without assuming the
majorant belongs to $\poly$. Summing the shorter paths gives
$D\le m(m+1)S/2$. Since $E\ge m(m+1)-2$ and $D\le n^2/4$,
\begin{equation}\label{eq:perim}
 2\le S\le S_0=2+\frac1{2(m+1)}+\delta,\qquad
 \frac{D(d')}{S}\ge1+\frac{L_m-\delta}{S_0}=\frac{n^2}{4S_0}.
\end{equation}
The moment proof before the strict use of $\poly$ gives
\[
 \frac{n^2 d_0}{8(1+d_0)}
       \le\frac{n^2}4-\frac{2D(d')}{S},\qquad d_0=\eta(1-\eta).
\]
Hence $d_0\le 2(S_0-2)/(4-S_0)\le .51/m$. First using
$\eta\le2d_0$, then $\eta=d_0/(1-\eta)$, gives $\eta\le .6/m$.
Restoring the perimeter in \eqref{eq:span} yields $M\ge1-.6/m$
and $W\le .8/\sqrt m$. The median peak has $X\ge M/2\ge3W$.
Whenever $X\ge3W$ and $X>0$ the radial test applies with $\rho=5/8$,
since $X-W\ge(5/8)\sqrt{X^2+W^2}$. Its gain coefficient is at least $1/4$.

In either case take $A$ to be the upper block of the median split.
Set $K=100$ for $m<128$ and $K=4$ otherwise. By \eqref{eq:chain}
and the path bound for each pair,
\begin{equation}\label{eq:arc}
   \sum_i w_i\ell_i\le K m^2\delta,\quad
   \operatorname{diam} A\le\frac{K m^2\delta}{m-1}\le .02,\qquad
   h_A\le 2K\delta\le .01 .
\end{equation}

\smhead{The cap.}
Choose $k$ to be the endpoint carrying at least half the mixture in
\eqref{eq:chain}, and let $B$ be the rest of the cap. Write $i,o$
for its ends adjacent to $k,A$ respectively. Nonnegativity of the
mixture gives $F_k(d')\ge-m^2\delta$. Thus \eqref{eq:majorant} gives
\begin{equation}\label{eq:lossmaj}
 0\le g\le 2\delta/L_m,\quad
 \sum_{j<l}(d'_{jl}-d_{jl})\le2m^2\delta,\quad
 0\le d'_{jk}-d_{jk}\le2m\delta .
\end{equation}
Since $L_m\ge m^2$, setting $e=\sqrt g/\mu$ gives
$(m+1)e=(2m+3)\sqrt g\le .035$, and at most $.003$ for $m\ge128$.
So $\sqrt g\le\nu$ and $|p_j-p_l|\le\sqrt g$. In particular
\begin{equation}\label{eq:potentials}
     p_A=\mu(a+h_A)+\nu b,\quad
     p_B=\mu(a+h_B)+\nu c,\quad p_k=\mu(b+c)
\end{equation}
imply $|b+c-2b_*|\le e/2$ and
$|b-c-(m+1)(h_B-h_A)|\le(m+1)e$.

Write $D_o=d(o,B)$, $a_o=d(o,A)$, $c_j=d(j,k)$ for $j\in B$,
and let $L_B$ be the path length along $B$. In the finite expression
for $C_{\rm far}$ all positive terms are sides. Hence
$C_{\rm far}(d)\ge C_{\rm far}(d')\ge0$. Subtract it from
$F_k(d)$ and divide by $m^2$ to get
\[
        c_i+L_B-c+a_o-a-h_B/2\le\delta .
\]
The path via each vertex of $B$ gives $c_i+L_B\ge c+D_o$ by
averaging. Also
$(p_o-p_B)/\mu=D_o-h_B+a_o-a+s(c_o-c)$ and $|c_o-c|\le D_o$.
Consequently
\begin{equation}\label{eq:charge}
                    h_B/2\le sD_o+\delta+e .
\end{equation}

For $m<128$ the majority orientation in \eqref{eq:mixture} and
\eqref{eq:cap} gives
\[
 L_B\le\frac{4m^4\delta}{(m-1)^2}\le .052,\qquad h_B\le L_B/2 .
\]
Indeed each edge separates at most $m^2/4$ unordered pairs in $B$.
Using $D_o\le L_B$ gives $(m+1)h_B\le .175$ by \eqref{eq:charge}.

For $m\ge128$ we will apply the radial test again at the opposite
end. At least half of $A$ are weakly closer to $k$ than to $o$
in $d'$. On this subset the mean enlargement of the distance to $o$
is at most $4m\delta$ by \eqref{eq:lossmaj}. Therefore
$a_o\ge b-4m\delta-2\operatorname{diam} A\ge b-14m\delta$.
Comparing $p_o$ with $p_k$ gives $D_o\le c+14m\delta+e$.
It follows from \eqref{eq:charge} that
\[
 b-c\le 2c+28m\delta+2e+2(m+1)\delta+3(m+1)e\le2c+.015 .
\]
Thus $c\ge .24$ by the bound on $b+c$. If the median coordinate
is $c_0$ with minimum zero, then $c\le\sqrt{c_0^2+W^2}$, so
$c_0\ge3W$ and $c_0>0$. The cap has the $m+1$ smallest
projections, so its maximum is the median $c_0$, attained at an
endpoint by monotonicity. Remove this endpoint. A vertex at zero
remains, so the bottom $m$-block has depth $c_0$ for the reversed
projection. It satisfies \eqref{eq:arc} with $K=4$.
It cannot contain $k$, since this would give $c\le5m\delta+1/m$.
So this block is $B$, with $\operatorname{diam} B\le5m\delta$
and $h_B\le8\delta$.

\smhead{Charging both blocks to the score.}
In both regimes $(m+1)h\le .175$, so $|b-c|\le .21$ and both
$b,c$ differ from $b_*$ by at most $.11$. Also $h_B\le .026$,
$\sqrt g\le .005$ and \eqref{eq:longmass} gives $a\ge .95$.
These same bounds before rounding imply the convergence assertion.
Indeed both diameters, $(m+1)h$ and $(m+1)e$ tend to zero as
$m\delta\to0$. Use \eqref{eq:lossmaj} for distances to $k$ and for
the average enlargement between the long blocks.

In the majorant, distances from $k$ to either block are at most
$7/12+.11+.052+2m\delta<.75$. Every point of a block edge is at
least $a-\operatorname{diam} A-\operatorname{diam} B>.87$ from
each vertex of the other block, by convexity of the norm and averaging.
Thus either block can serve as the far block with all its vertices
strictly closer to $k$ than to the other cap endpoint. The cap angle
along its edges is acute, with sine at most $.75/.87$ by the sine
law. The two radial unit vectors therefore satisfy $P\cdot Q\ge1/2$.
The penalty vanishes, and
\[
       m|iP-(m-i)Q|\le m^2-w_i(1+P\cdot Q)
\]
by $\sqrt{1-u}\le1-u/2$. As in Section~\ref{sec:anglelocal},
integrating without the penalty gives at least $w_i\ell_i/2$ per
edge of $C_{\rm far}$, using the path upper bound on its subtracted
pair sum. By \eqref{eq:mixture} and \eqref{eq:majorant},
$F_k(d)\ge F_k(d')\ge m^2h_A/4$ and likewise for $B$.
This proves \eqref{eq:budget}.
\end{proof}

\subsection{An exact finite comparison}

For $Y\in A$ the mean $d(Y,A)$ is at most $m h_A/2$, since pairs
containing $Y$ occur twice in the ordered sum. This bounds the
error in replacing the mean distance from $A$ to any site by that
from $Y$. Also $d(Y,Y')\le d(Y,A)+d(Y',A)$ for $Y'\in A$.
In \eqref{eq:shortmass} the internal means cost at most $(m+1)h/2$,
and replacing the mean by one entry costs at most $mh/2$.
In \eqref{eq:longmass} the two replacements cost at most $mh$
in total and the mass terms are smaller since $\nu<\mu$.
Using \eqref{eq:budget} and $4\mu\nu L_m=m-1$ gives
\begin{equation}\label{eq:master}
 \Delta\le\frac{\sqrt g}{2\nu}+\frac{g}{4\mu\nu}+(m+1)h
          = B_m(\delta-z)+(m+1)h .
\end{equation}
For $0<\delta\le T_m$ we have
\[
 B_m(\delta)-B_m(\delta-z)\ge
 \left(\frac{c_m'}{2\sqrt\delta}+\frac1{m-1}\right)z
 \ge 4(m+1)z+\frac{z}{m-1} .
\]
Since $h\le4z$, this proves $\Delta\le B_m(\delta)$, strictly
if $z>0$. The case $\delta=0$ is Theorem~\ref{th:main}.
More generally \eqref{eq:master} gives
$\Delta\le B_m(\delta)+4(m+1)\delta$ for $m\delta\le10^{-4}$.
Together with $\Delta\le1$, this yields
$\Delta\le c_m'\sqrt\delta+O(m\delta)$ for all $m,\delta$.

\begin{prop}[Exact extremizers on the first branch]\label{prop:first}
For $0<t\le T_m$ the maximum in \eqref{eq:exact}
is attained by a unique array up to rotation and reflection.
It has the same three arcs as at equality. Its maximizing class
masses are proportional to $\mu,\mu+\sqrt{t/L_m},\nu$ on $A,B,\{k\}$.
\end{prop}
\begin{proof}
Write $r=\sqrt{t/L_m}<\nu$. Take three unit vectors $U,V,W$ in the
plane with
\begin{equation}\label{eq:gram}
                    \mu U+(\mu+r)V+\nu W=0 .
\end{equation}
These exist by the strict triangle inequalities on the coefficients.
Use the three squared chord lengths divided by four as distances,
for instance $b=|U-W|^2/4$. They form a metric triangle, hence admit
a planar realization. Indeed the origin is strictly inside the triangle
on the unit circle, so the triangle is acute and its squared sides
satisfy the strict triangle inequalities. Repeat the sites on the
three arcs. The matrix $\mathbf1\mathbf1^\top-2d$ is the Gram matrix
of the repeated vectors. Thus $C=1$ by \eqref{eq:gram} and
$g=r^2,\ q_B=-r$. On any such constant arcs $F_k=0$ by the cross
counts in Section~\ref{sec:equality}. Hence $\delta=t$ and
$b_*-b=B_m(t)$ by \eqref{eq:shortmass}.
Since $B_m(t)<.013$ in this range, the closest of
$0,b_*,a_*$ to this distance is $b_*$, so no rotation can reduce
the error. This proves the lower bound in \eqref{eq:exact}. In
particular the construction still supplies that lower bound for
$t=O(1/m^2)$ as $m\to\infty$, with any fixed implied constant.

For equality in the upper bound we need $\delta=t$ and $z=h=0$.
Thus both arcs are constant. The error in \eqref{eq:longmass}
is strictly smaller than $B_m(t)$ since $\mu>\nu$. After a possible
reflection, equality in \eqref{eq:shortmass} requires $q_B=-r$.
Hence $N(\ell+r e_B)=0$. All three masses are positive, so the
three-class matrix annihilates this vector by stationarity of $N$.
Its diagonal entries are one, and these three linear equations
determine all three off-diagonal entries uniquely (the absolute
determinant is $2\mu(\mu+r)\nu$). They are the Gram entries above.
That Gram matrix has rank two, giving the stated maximizing masses.
\end{proof}

\subsection{The complete answer on three constant arcs}\label{sec:three}

The three-block problem can be solved at every deficit. Let
$M_m^{(3)}(t)$ denote the same supremum as $M_m(t)$ restricted to
lists constant on consecutive arcs of sizes $m,1,m$. We allow sites
to coincide. Put
\[
 u_*=\frac1{2(m+1)},\qquad v=\sqrt{\frac{t}{m^2-1}},\qquad
 t_0=L_m\nu^2=\frac{m-1}{4(m+1)} .
\]
Then
\begin{equation}\label{eq:three}
 M_m^{(3)}(t)=\max\big\{\min\{b_*,B_m(t)\},\
                 \min\{a_*,2u_*v+v^2\}\big\}\qquad(t\ge0).
\end{equation}
The same formula holds over arbitrary metric spaces.

\begin{proof}
Write $a,b,c$ for the three distances as before. The original singleton
always gives the smallest error. Indeed a different singleton belongs to
one of the old long arcs, so its distance zero to another member of that
arc costs $b_*$. This covers both short-distance errors since $b,c\in[0,1]$
and $b_*>1/2$. Every shift also places some pair from opposite old long
arcs in opposite new long arcs. Indeed number the old arcs $0,\dots,m-1$
and $m,\dots,2m-1$. At least one of the pairs $(0,m)$ and $(1,m+1)$
avoids the new singleton. Its two indices are too far apart to lie
in one new arc.

Here $z=h=0$ for the original singleton. If $t\le t_0$ we have
$\sqrt g\le\nu$, so the same mass tests give $\Delta\le B_m(t)$
without localization. The construction \eqref{eq:gram} attains this
for $0<t<t_0$. At $t_0$ take $a=c=1$, $b=0$. Its capacity is one
and its error is $b_*=B_m(t_0)$. This supplies the first term in
\eqref{eq:three} for all $t$, by monotonicity of the supremum.

To handle the long distance set $u=\sqrt{1-a}$. Testing masses
proportional to $1,1,2s$ gives $a+2s(b+c)\le(1+s)^2$ for $s>0$.
Take $s=u$, or let $s\downarrow0$ if $u=0$, to get $b+c\le1+u$.
Consequently
\[
 E=(m^2-1)a+(m-1)(b+c)
     \le L_m-(m^2-1)(u-u_*)^2 .
\]
So $|a-a_*|\le\min\{a_*,2u_*v+v^2\}$. For $t\ge t_0$ this and the
short-distance bound $b_*$ finish the upper estimate.
The long-distance bound is always attained by taking
$u=\min\{1,u_*+v\}$, $a=1-u^2$, $b=c=(1+u)/2$. These are planar
triangle distances, allowing degeneracy, and for $X+Y+Z=1$,
\[
             1-Q(X,Y,Z)=a(X-Y)^2+(1-(1+u)(X+Y))^2 .
\]
The masses proportional to $1,1,2u$ give capacity one. This proves
\eqref{eq:three}.
\end{proof}

Thus $B_m(t)$ is exact within this class all the way to $t_0\to1/4$.
The unrestricted problem changes regime at scale $m^{-2}$.

\section{Where the triangle ceases to be optimal}\label{sec:transition}

We next compute the exact cost, to first order, of separating a
long arc. In this section $m\to\infty$ and $m\delta\to0$.
Use the arcs of Lemma~\ref{lem:local}. In particular $h=O(\delta)$
and all within-arc distances are $O(mh)$. We have
\begin{equation}\label{eq:excess}
      a\to1,\quad b,c\to1/2,\qquad b+c-a=\frac{1}{2m}+o(1/m).
\end{equation}
Indeed $2\mu(b+c)=1-q_k$ and the bound on $q_k$ gives
$b+c-2b_*=O(\sqrt\delta/m)$, while \eqref{eq:longmass} gives
$a-a_*=O(h+\sqrt\delta/m)$.

\begin{lemma}[Cost of separating an arc]\label{lem:cost}
Suppose $h>0$ and, uniformly within each long arc,
\begin{equation}\label{eq:station}
                      |p_i-p_j|=o(h).
\end{equation}
Then $z\ge(1/\kappa-o(1))h$.
\end{lemma}
\begin{proof}
For $Y\in A$ write
\[
 D_Y=d(Y,A),\qquad a_Y=d(Y,B),\qquad b_Y=d(Y,k),\qquad
 U_Y=D_Y+a_Y-a,\quad V_Y=D_Y+b_Y-b.
\]
Both $U_Y,V_Y$ are nonnegative by the triangle inequality. Averaging
\eqref{eq:station} over the class and applying \eqref{eq:potentials}
gives
\begin{equation}\label{eq:uv}
 U_Y=h_A-s(b_Y-b)+o(h)=h_A+sD_Y-sV_Y+o(h).
\end{equation}
Majorization of a quadrilateral preserves its sides and increases
neither diagonal on passage back to the CAT(0) space. Thus Euclidean
Ptolemy applies to the original distances. For independent uniform
$X\in A$, $W\in B$ use it on $X,Y,W,k$ in that order. Averaging
gives $a b_Y\le D_Y c+a_Y b$. Consequently
\[
  (a+sb)(b_Y-b)\le D_Y(c-b)+b h_A+o(h)=o(mh).
\]
In particular $b_Y-b\le o(mh)$, a one-sided estimate.

\smhead{Two triangle deficits.}
We show that
\begin{equation}\label{eq:vbound}
             V_Y\ge \left(\frac74-\sqrt{\frac32}\right)h_A+o(h).
\end{equation}
The coefficient exceeds $1/2$. We may suppose $V_Y\le h_A$.
For the same $X,W$ write
\[
 \begin{gathered}
 l=d(X,Y),\quad A_0=d(X,W),\quad B_0=d(X,k),\quad C_0=d(k,W),\\
 u=l+d(Y,W)-A_0,\quad v=l+d(Y,k)-B_0,\quad P=B_0+C_0-A_0 .
 \end{gathered}
\]
Thus $u,v,P\ge0$ and $\E u=U_Y,\ \E v=V_Y$.
Majorize the quadrilateral $X,Y,k,W$ in this order. Its planar
diagonals $B'_0,R'$ from $X$ to $k$ and from $Y$ to $W$ satisfy
$B_0\le B'_0\le B_0+v$ and $R'\ge d(Y,W)$.
Let $e_Y,e_k,e_W$ be unit directions in this plane from $X$.
If $l=0$ the estimates with factor $l$ are trivial. Otherwise
the cosine law gives
\begin{align*}
 u&\le l+R'-A_0
     =\frac{lA_0|e_Y-e_W|^2}{R'+A_0-l}
     \le(1+o(1))\frac l2|e_Y-e_W|^2,\\
 v&\ge l+d(Y,k)-B'_0
     =\frac{lB'_0|e_Y-e_k|^2}{d(Y,k)+B'_0-l}
     \ge\frac l2|e_Y-e_k|^2,\\
 \frac l2|e_k-e_W|^2
   &=l\frac{(C_0+B'_0-A_0)(C_0+A_0-B'_0)}{2A_0 B'_0}
     \le (1+o(1))l(P+v).
\end{align*}
All errors are uniform since $l=O(mh)=o(1)$ and
$(A_0,B_0,C_0)\to(1,1/2,1/2)$ uniformly. Apply the triangle
inequality first for unit directions, then in $L^2$ of the samples, to get
\[
             \sqrt{U_Y}\le(1+o(1))
              \left(\sqrt{V_Y}+\sqrt{\E[l(P+v)]}\right).
\]
Here $\E[lv]=o(h)$. Also $\E|l-D_Y|\le h_A$ by comparison with an
independent copy of $X$. Since $\sup P=o(1)$,
\[
                 \E[lP]=D_Y\E P+o(h)=\frac{D_Y}{2m}+o(h)
\]
by \eqref{eq:excess}. Using \eqref{eq:uv}, we conclude
\[
   \sqrt{V_Y}\ge \sqrt{h_A+D_Y/m}-\sqrt{D_Y/(2m)}+o(\sqrt h).
\]
Put $\Psi(t)=(\sqrt{1+t}-\sqrt{t/2})^2$ for $0\le t\le1/2$.
For $h_A>0$ this yields
$V_Y\ge h_A\Psi(D_Y/(m h_A))+o(h)$, also valid if $V_Y>h_A$.
Indeed $\Psi$ decreases strictly from $1$ to $7/4-\sqrt{3/2}$.
This proves \eqref{eq:vbound}, trivially true if $h_A=0$,
and also its counterpart on $B$.

\smhead{The two ends of each arc.}
Write $i_A,o_A$ for the endpoints of $A$ adjacent to $k$ and
to $B$, and $L_A$ for its length. Use the corresponding notation
on $B$, there writing $c_Y=d(Y,k)$ and $a_Y=d(Y,A)$. Put
\[
 \begin{aligned}
 T_A&=L_A+b_{i_A}-b+a_{o_A}-a-h_A/2,\\
 T_B&=L_B+c_{i_B}-c+a_{o_B}-a-h_B/2,\\
 J&=a_{o_A}+a_{o_B}-d(o_A,o_B)-a .
 \end{aligned}
\]
Then $z=T_A+T_B-J$ by expanding the score, since
$D+(m-1)R_k=m^2(a+b+c+(h_A+h_B)/2)$.
Averaging the paths from the two ends gives
$L_A\ge D_{o_A}+D_{i_A}$. Thus
\[
 T_A\ge V_{i_A}+h_A/2-s(b_{o_A}-b)+o(h)
        \ge V_{i_A}+h_A/2+o(h)
\]
by \eqref{eq:uv} and the one-sided estimate. Keep the signed
term on $B$. Since $d(o_A,o_B)\ge a_{o_A}-D_{o_B}$,
\[
 J\le a_{o_B}-a+D_{o_B}=h_B-s(c_{o_B}-c)+o(h).
\]
It follows that $T_B-J\ge V_{i_B}-h_B/2+o(h)$.
Taking $A$ to be the arc with $h_A=h$, we obtain
\begin{equation}\label{eq:costslack}
 z\ge\left(\tfrac12+\Psi\left(\frac{D_{i_A}}{mh}\right)\right)h
            +\big(\Psi(1/2)-\tfrac12\big)h_B+o(h).
\end{equation}
This proves the lemma since $1/2+\Psi(1/2)=1/\kappa$ and
$\Psi(1/2)>1/2$.
\end{proof}

\subsection{Two uses of near stationarity}

If $w$ is nonnegative and each of its entries on the long arcs is
at least $m^{-3/2}$, put $v=m^{-3/2}$. Testing
$N(w\pm v(e_i-e_j))\ge0$ within either long arc gives
\begin{equation}\label{eq:transfer}
            |(dw)_i-(dw)_j|\le \frac{N(w)}{4v}+v d_{ij}.
\end{equation}
In particular, with $w=\ell$ this is $O(\delta/\sqrt m)$.
We may take $\delta>0$ by Theorem~\ref{th:main}.
If $h/\delta$ stays bounded below by a positive constant,
Lemma~\ref{lem:cost} applies. If $h/\delta\to0$, the last term
of \eqref{eq:master} is already $o(m\delta)$. Passing to subsequences
of $h/\delta\in[0,4]$ thus proves
\begin{equation}\label{eq:asymptotic}
       \Delta\le c_m'\sqrt{\delta-z}+\kappa m z+o(m\delta).
\end{equation}
Maximizing over $z$ gives the upper bound in \eqref{eq:modulus},
since the maximum is increasing in $\delta$. Equivalently one may
apply \eqref{eq:asymptotic} to arrays within $o(mt)$ of the supremum.

A sharper use of \eqref{eq:transfer} controls the endpoint of the
\emph{exact} formula. Fix $0<\lambda_0<\lambda_*$. We claim that
for all sufficiently large $m$, if $0<\delta\le\lambda_0/m^2$
and $h>0$, then $\Delta<B_m(\delta)$. Otherwise take a contrary
sequence with $h/\delta$ converging in $[0,4]$ by subselection.
If its limit is positive, \eqref{eq:station} holds as above.
Suppose $h=o(\delta)$. The internal distances are
$O(mh)=o(\sqrt\delta)$ and the errors on $A\times B$ are
$O(mh+\sqrt\delta/m)=o(\sqrt\delta)$ by \eqref{eq:longmass}.
Thus some distance from $k$ differs from $b_*$ by at least
$B_m(\delta)$. Exchange $A,B$ if needed so that its other end
lies in $A$. Comparing \eqref{eq:shortmass} with
$B_m(\delta)\ge B_m(\delta-z)$ yields
\[
                    \sqrt g-|q_B|=O(h).
\]
Indeed, replacing the entry by its class mean and dropping the internal
means costs at most $(m+1)h$. The unused mass term
$(\sqrt g-|q_B|)/(2\nu)$ cannot exceed this cost.
Choose the sign in $w=\ell\pm\sqrt g\,e_B$ to minimize $N(w)$.
Since $\sqrt g\le\sqrt{\delta/L_m}=O(m^{-2})$,
\[
         0\le N(w)\le2\sqrt g(\sqrt g-|q_B|)=O(h/m^2).
\]
The perturbation changes potential differences by at most
$\sqrt g\,d_{ij}=O(h/m)$ within an arc, and the entries still
exceed $m^{-3/2}$. This time \eqref{eq:transfer} gives
\eqref{eq:station} even when the dispersion is arbitrarily small.

In both cases we can now use Lemma~\ref{lem:cost} with error $o(h)$.
But \eqref{eq:master} would give
\[
      (m+1)h\ge B_m(\delta)-B_m(\delta-z)
            \ge \frac{c_m'z}{2\sqrt\delta}
            \ge \left(\frac{1}{2\kappa\sqrt{\lambda_0}}-o(1)\right)mh ,
\]
impossible by the choice of $\lambda_0$. For $h=0$ we have $z=0$
and the triangle comparison is exact. Together with the lower
construction \eqref{eq:gram}, this proves
$\liminf m^2t_m\ge\lambda_*$.

\subsection{A planar family with two independent losses}\label{sec:four}

Put $\epsilon=1/m$ and retain $s=1/(m+1)$. For any nonnegative
$x,w\to0$ with $x+w>0$, we will construct examples satisfying
\begin{equation}\label{eq:family}
 \delta=(9/2-\sqrt6)\epsilon x+w^2+o(\epsilon x+w^2),
 \qquad \Delta\ge2x+w+o(x+w).
\end{equation}
The parameter $x$ moves one point away from the first long block.
The parameter $w$ changes the triangle. To separate the two costs
we prescribe the potentials before imposing planarity.

Use sites $X,Y,Z,W$ in cyclic order with multiplicities $m-1,1,1,m$.
The singleton index $k$ is at $Z$. Before normalization the distances
are
\[
 XW=1,\quad XY=x,\quad YW=1-x+D_1,\quad XZ=b,\quad WZ=c,\quad
 YZ=b-x+E_1 .
\]
Here $b,c$ are site distances, temporarily replacing the arc means.
For $0\le E_1\le2\epsilon x$ set
\begin{equation}\label{eq:design}
 \begin{aligned}
 D_1&=(2\epsilon+s)x-sE_1,\qquad C_1=(1+\epsilon)(2x-D_1)+2w,\\
 b&=\frac{1+2\epsilon x-\epsilon E_1+sw-C_1}{2-s},\qquad c=b+C_1 .
 \end{aligned}
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=348pt,y=348pt,line cap=round,line join=round,
 every node/.style={font=\small,inner sep=1pt}]
\coordinate (x) at (0,0);
\coordinate (y) at (.110422572,.086063090);
\coordinate (z) at (.314520137,.154624261);
\coordinate (w) at (1,0);
\coordinate (old) at (.5,.142828569);
\fill[sea!4] (x)--(y)--(z)--(w)--cycle;
\draw[rulecol,dashed,line width=.8pt] (x)--(old)--(w);
\draw[sea!65,line width=.55pt] (x)--(z);
\draw[mute!45,line width=.55pt] (y)--(w);
\draw[ink,line width=1pt] (x)--node[below=4pt]{$1$}(w)
  --node[sloped,midway,below=3pt]{$c$}(z)--(y);
\draw[sea,line width=1.6pt] (x)--node[above left=3pt,text=sea]{$x$}(y);
\draw[clay,->,line width=.8pt,shorten <=4pt,shorten >=5pt] (old) to[bend right=24] (z);
\draw[clay!70,fill=white,line width=.85pt] (old) circle (2.6pt);
\foreach \s/\col in {x/sea,y/sea,z/clay,w/ocean}{
 \filldraw[draw=white,fill=\col,line width=.6pt] (\s) circle (3.3pt);
}
\node[below=4pt,text=sea,align=center] at (x) {$X$\\[-1pt]\footnotesize $m-1$ labels};
\node[above left=3pt,text=sea] at (y) {$Y$};
\node[above=5pt,text=clay] at (z) {$Z$};
\node[above right=4pt,text=mute] at (old) {$Z_0$};
\node[below=4pt,text=ocean,align=center] at (w) {$W$\\[-1pt]\footnotesize $m$ labels};
\end{tikzpicture}
\caption{A four-site example before normalization, drawn with
$m=12$, $x=.14$ and $w=1/(2\kappa m)$. The dashed sides give the
starting triangle $XZ_0W$. One label leaves $X$ for $Y$ and the
singleton moves from $Z_0$ to $Z$.}
\label{fig:four}
\end{figure}

\smhead{Realization.}
Place $X=(0,0)$ and $W=(1,0)$. For $x>0$, let $\phi,\alpha$ be
the angles above the horizontal of $XY,XZ$, as given by their
prescribed distances to $W$. Uniformly over the indicated $E_1$,
\[
 \begin{aligned}
 1-\cos\phi&=\frac{D_1(2-2x+D_1)}{2x}=(3+o(1))\epsilon,\\
 1-\cos\alpha&=\frac{(b+c-1)(1+c-b)}{2b}=(1/2+o(1))\epsilon .
 \end{aligned}
\]
Indeed $b,c\to1/2$ and $b+c-1=sb+2\epsilon x-\epsilon E_1+sw$.
The angles therefore exist for large $m$, with
$\phi=(\sqrt6+o(1))\sqrt\epsilon$ and
$\alpha=(1+o(1))\sqrt\epsilon$. For the resulting planar distance
$R(E_1)$ between $Y$ and $Z$,
\[
 x+R(E_1)-b
     =\frac{2bx(1-\cos(\phi-\alpha))}{R(E_1)+b-x}
     =(7/2-\sqrt6+o(1))\epsilon x .
\]
This continuous function takes values strictly between $0$ and
$2\epsilon x$. It has a fixed point, giving all six distances.
If $x=0$, set $Y=X$ and $D_1=E_1=0$, using only the formula for
$\alpha$.

\smhead{Maximum over the masses.}
Use the trial masses
$\ell=(\mu(1-\epsilon),\mu\epsilon,\nu,\mu)$ on the four sites.
Their potentials divided by $\mu$ are, by \eqref{eq:design},
\[
           P,\quad P,\quad P+sw,\quad P+2sw,\qquad P=1+\epsilon x+sb .
\]
Thus $C_0=Q_d(\ell)=2\mu(P+sw)$. For the capacity $C$ before
normalization we claim
\begin{equation}\label{eq:massgap}
             C-C_0=4\nu^2 w^2(1+o(1)).
\end{equation}
Indeed vary the four masses by $(-u-r/2-v,\,v,\,r,\,u-r/2)$.
The increase divided by four equals
\[
 \begin{aligned}
  &2\nu wu-u^2+(c-b)ur-\big((b+c)/2-1/4\big)r^2\\
  &\hspace{24mm}{}+v\big[(-2x+D_1)u+(-x-D_1/2+E_1)r\big]-xv^2 .
 \end{aligned}
\]
The second line is bounded above by $O(x)(u^2+r^2)$ by completing
the square, and vanishes for $x=0$. Hence the increase divided by
four is at most $2\nu wu-(1-o(1))u^2-(1/4-o(1))r^2$.
Conversely $r=v=0$, $u=\nu w$ is feasible and gives exactly
$\nu^2w^2$. This also proves zero gain when $w=0$.

\smhead{Score and displacement.}
Here the raw score is
\[
    F_k/m^2=(1-\epsilon)E_1+\epsilon(1+\epsilon)x-\epsilon D_1 .
\]
For example, the mean from the first block to the last is
$1-\epsilon(x-D_1)$, the mean to $Z$ is $b-\epsilon(x-E_1)$ and
the internal mean is $2\epsilon(1-\epsilon)x$.
Divide by $C\to1$ and use $4L_m\nu^2\to1$.
The deficit $(F_k/m^2+L_m(C-C_0))/C$ has the first expansion
in \eqref{eq:family}. At $x=w=0$ let
$b_0=1/(2-s)$ and $C_{\rm base}=2\mu(1+sb_0)$, so
$b_0/C_{\rm base}=b_*$. By \eqref{eq:design} and \eqref{eq:massgap},
\[
       b=b_0-x-w+O(\epsilon(x+w)),\qquad C-C_{\rm base}=O(\epsilon(x+w)).
\]
Hence $YZ/C=b_*-2x-w+o(x+w)$. The closest possible entry in
any rotation is $b_*$, proving \eqref{eq:family}.

\subsection{Completing the transition law}

Write $\gamma=9/2-\sqrt6=2/\kappa$. For $m^2t\to\lambda>\lambda_*$
finite, choose $\lambda_*<\lambda'<\lambda$ and take
\[
      w=\frac1{2\kappa m},\qquad x=\frac{\lambda'-\lambda_*}{\gamma m}.
\]
Then $m^2\delta\to\lambda'$ and $\liminf m\Delta\ge\Phi(\lambda')$.
Let $\lambda'\uparrow\lambda$. The resulting lower bound is strictly
larger than $\sqrt\lambda$. This proves $\limsup m^2t_m\le\lambda_*$
by taking $t=\lambda/m^2$. For $m^2t\to\infty$, $mt\to0$, use
$w=0$, $x=(1-\xi)mt/\gamma$ with fixed $0<\xi<1$ and then let
$\xi\downarrow0$. Below and at the transition the three-site example
suffices. The upper bound in \eqref{eq:asymptotic} matches these
values, since its maximum is at $z=0$ or
$z=t-(c_m')^2/(4\kappa^2m^2)$ when positive.
If $m^2t\to0$, \eqref{eq:exact} gives the required $o(mt)$ error
directly. Subsequence selection now proves \eqref{eq:modulus} in full.

Finally take $w=0$ in \eqref{eq:family}. There are constants
$\eta>0$ and $N$ such that for every $m\ge N$ and $0<x<\eta$
there is a planar example with
$\delta\le(\gamma+1)x/m$ and $\Delta\ge x$.
Otherwise we could take $m\to\infty$ and $x\to0$ with these bounds
failing, contradicting the joint estimates just proved. If $mt\ge c>0$
on a subsequence, fix $0<x<\min\{\eta,c/(\gamma+1)\}$.
Then $M_m(t)\ge x$ on its tail. This proves the last assertion of
Theorem~\ref{th:stability}.
\qed

\subsection{The shape of every nearly sharp list}\label{sec:shape}

The upper bound forces the fourth site to come from the end of a
long block next to the singleton. This identifies the full distance
table to first order, including the labels.

\begin{theorem}[Rigidity at the stability scale]\label{th:shape}
Let $m\to\infty$, $t>0$, $mt\to0$ and consider normalized lists
with $\delta\le t$. Put
\[
 w=\min\{\sqrt t,1/(2\kappa m)\},\qquad
 x=\tfrac12\kappa m(t-w^2),\qquad R=2x+w .
\]
Then $R\sim M_m(t)$. We have $\Delta/M_m(t)\to1$ if and only if,
after a cyclic shift and possibly a reversal for each list, the
ordered classes $X,Y,Z,W$ of sizes $m-1,1,1,m$ satisfy the table below
with a uniform additive error $o(R)$.
\begin{equation}\label{eq:shape}
\begin{array}{c|cccc}
       &X&Y&Z&W\\ \hline
 X & 0 & x & b_*-x-w & a_*\\
 Y &   & 0 & b_*-2x-w & a_*-x\\
 Z &   &   & 0 & b_*+x+w\\
 W &   &   &   & 0
\end{array}
\end{equation}
A diagonal entry describes all pairs within that class.
\end{theorem}

\begin{proof}
Replacing $c_m'$ by $1$ in \eqref{eq:modulus} changes the maximum
by $O(\sqrt t/m)$. The new maximum is $R$, which dominates both
$\sqrt t$ and $\kappa mt$. Thus $M_m(t)\sim R$. The table suffices
because the entry $YZ$ differs by $R+o(R)$ from $b_*$, its nearest
possible value in any rotated equality array.

Conversely, assume $\Delta\sim R$. We may pass to subsequences with
$m^2t\to\lambda\in[0,\infty]$ and $z/t,\delta/t$ converging, using
Lemma~\ref{lem:local}. It suffices to produce the required labelling
on each such subsequence, since we can minimize the table error
over the finitely many labellings at each size. When $\lambda=0$ we have $mh\le4mt=o(R)$.
For $0<\lambda<\infty$, write $u=\lim z/t$ and $v=\lim\delta/t$.
By \eqref{eq:asymptotic},
\[
  \Phi(\lambda)\le\sqrt{\lambda(v-u)}+\kappa\lambda u,\qquad
                     0\le u\le v\le1 .
\]
The right side has its unique maximum at $v=1$,
$u=\max\{0,1-\lambda_*/\lambda\}$. For $\lambda=\infty$ divide
\eqref{eq:asymptotic} by $mt$ to see that $z/t\to1$.

If $\lambda\le\lambda_*$, then $x=o(R)$ and $mh=o(R)$.
Both long blocks have diameter $o(R)$ and $a=a_*+o(R)$ by
\eqref{eq:longmass}. Since $b+c=2b_*+o(R)$, an error of size
$R+o(R)$ forces $b=b_*-R+o(R)$ and $c=b_*+R+o(R)$ after a
possible reversal. This gives the table with the last member of
the first block used as $Y$.

Suppose now that $\lambda>\lambda_*$. We have $x\asymp R$,
$\kappa m z=2x+o(R)$ and $c_m'\sqrt{\delta-z}=w+o(R)$.
By \eqref{eq:master}, $mh\ge2x+o(R)$, so $h$ is comparable to
$\delta$. Hence \eqref{eq:station} holds, and Lemma~\ref{lem:cost}
gives $mh=2x+o(R)$ and $z/h\to1/\kappa$.
Choose the orientation with $h_A=h$. By \eqref{eq:costslack}
and strict decrease of $\Psi$, we must have
\[
        h_B=o(h),\qquad D_{i_A}=(1/2+o(1))mh=x+o(R).
\]
Also $V_{i_A}=O(h)$ by the bounds on $T_A,T_B-J$.
Set $Y=i_A$, $X=A\setminus\{Y\}$, $Z=k$ and $W=B$.
The ordered sum within $X$ is $m^2h-2mD_Y=o(m^2h)$.
Any pair in $X$ has distance at most this sum divided by $|X|$,
by averaging paths through members of $X$. Thus $X$ and $W$
both have diameter $o(R)$. Every $XY$ distance is $x+o(R)$.
Also $U_Y=O(h)$ by \eqref{eq:uv}, so $a_Y=a-x+o(R)$ and
$b_Y=b-x+o(R)$. Removing $Y$ changes the means by
\[
 d(X,W)-a=\frac{a-a_Y}{m-1},\qquad
 d(X,Z)-b=\frac{b-b_Y}{m-1},
\]
both $O(R/m)$. The diameter bounds therefore give the same estimates
entrywise up to $o(R)$.

Finally $a=a_*+o(R)$, $b+c=2b_*+o(R)$ and
\eqref{eq:shortmass} gives $b=b_*-x-w'+o(R)$ for
$w'=-q_B/(2\nu)$ with $|w'|\le w+o(R)$. This gives
\eqref{eq:shape} with $w'$ in place of $w$. Every error except
that at $YZ$ is at most $x+w+o(R)$ for this choice of singleton.
Thus $|2x+w'|\ge2x+w+o(R)$. Since $x\asymp R$, this forces
$w'=w+o(R)$, completing the proof.
\end{proof}

\section{Three sites with arbitrary multiplicities}\label{sec:sites}

Write $\widehat M_m(t)$ for the worst error on at most three sites,
allowing all orders and multiplicities. Every three-point metric is planar.
Theorem~\ref{th:allthree} gives the full law for $m\ge5$.

\begingroup\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=18pt,y=15.6pt,
 every node/.style={inner sep=0pt,font=\small}]
\foreach \row/\values/\labeltext/\outcome in {
3/{A,A,A,A,A,B,B,B,B,B,C}/{$0\le t<g_5$}/{triangle deformation},
2/{A,A,A,A,A,B,B,B,B,C,C}/{$t=g_5$}/{repeated singleton},
1/{A,A,A,A,B,B,B,B,C,C,C}/{$t=\sigma_5$}/{copies in opposite blocks},
0/{A,A,A,A,B,C,C,B,B,B,B}/{$t_1<t<t_2$}/{$A,B$ in the same block}}{
 \foreach \s [count=\i from 0] in \values {
   \def\one{A}\def\two{B}
   \ifx\s\one\def\col{sea}\else\ifx\s\two\def\col{ocean}\else\def\col{clay}\fi\fi
   \fill[\col!10,rounded corners=2pt] (\i-.45,\row-.42) rectangle (\i+.45,\row+.42);
   \node[text=\col,font=\sffamily\bfseries\footnotesize] at (\i,\row) {\s};
 }
 \node[left=14pt] at (0,\row) {\labeltext};
 \node[right=14pt, text=mute] at (10,\row) {\outcome};
}
\end{tikzpicture}
\caption{Orders attaining the three-site bound at four deficit budgets for $m=5$.}
\label{fig:orders}
\end{figure}

\endgroup

\begin{prop}[First change of multiplicities]\label{prop:second}
For $m\ge3$ put
\[
 x=m^2-m-1,\qquad y=2m-1,\qquad z=2m-3,\qquad H=xy+xz+yz ,
\]
and set
\begin{equation}\label{eq:second}
 g_m=L_m-\frac{H^2}{4xyz}
   =\frac{(m-2)(4m^3-5m^2-8m+11)}{4(m+1)xyz}\sim\frac1{4m}.
\end{equation}
Every normalized list on at most three sites with $\delta<g_m$
consists of three distinct sites on arcs of sizes $m,m,1$.
At $\delta=g_m$ the only other possibility has arcs of sizes
$m,m-1,2$, with the three distances determined by these sizes.
In particular
\begin{equation}\label{eq:jump}
 \widehat M_m(t)=B_m(t)\quad(0\le t<g_m),\qquad
 \widehat M_m(g_m)=b_*>B_m(g_m).
\end{equation}
\end{prop}

\begin{proof}
We refine the cut comparison of Tomar \cite[Proposition~8.10]{tomar}.
Write $T=m(m+1)-2$ and $R=H^2/(4xyz)$. For a site occurring
$a_i$ times, let $c_i$ count the complement edges leaving its class.
If the class has $k_i$ runs around the cycle, exactly $2k_i$ sides
leave it. Thus
\[
     c_i=\bar c_i-2(k_i-1),\qquad \bar c_i=a_i(n-a_i)-2\le T .
\]
The arcs with sizes $m,m-1,2$ give pair counts $x,y,z$ in that order
for pairs $12,13,23$, hence cuts
$c^*=(x+y,x+z,y+z)=(T,T-2,4m-4)$. The numbers
\[
   q_1=1-2xy/H,\qquad q_2=1-2xz/H,\qquad q_3=1-2yz/H
\]
sum to one and satisfy $R q_i^2=R-c_i^*$. They are positive,
since $x\ge y\ge z$ and $H-2xy=2m^2-6m+5>0$.
Thus $T<R<L_m$ by \eqref{eq:second}, so $0<g_m<t_0<1/4$.
One site has zero capacity. Two normalized sites have distance one
and give $E\le T$.

\smhead{A mass test.}
Write the three distances as $l_i+l_j$ for $i\ne j$, with $l_i\ge0$
by the triangle inequalities. Then $E=\sum_i c_i l_i$ and a law of
class masses $p_i$ gives $Q=4\sum_i p_i(1-p_i)l_i\le\sum_i l_i$.
In particular $\sum_i l_i\ge C=1$.
If
\begin{equation}\label{eq:rootcut}
                  s_R:=\sum_i\sqrt{R-c_i}\ge\sqrt R ,
\end{equation}
put $q'_i=\sqrt{R-c_i}/s_R$ and $p_i=(1-q'_i)/2$. Since $c_i\le T<R$,
these are interior probability vectors. Now
\[
  4R p_i(1-p_i)-c_i=(R-c_i)(1-R/s_R^2)\ge0 .
\]
Multiplying by $l_i$ and summing gives $E\le RQ\le R$. If
\eqref{eq:rootcut} is strict, all three coefficients are positive,
so $E<R$ even if one arm vanishes.

\smhead{The second partition.}
If sizes $m,m,1$ do not form three arcs, at least one long class
is not an arc. The three cuts are bounded, after ordering, by $T,T-2,2m-2$,
so \eqref{eq:rootcut} is strict by comparison with $c^*$.
For other sizes put $\tau=1/4-(R-T)\in(0,1/4)$,
$t_i=|a_i-n/2|$ and $f(t)=\sqrt{t^2-\tau}$ for $t\ge1/2$.
It suffices to compare $\sum_i f(t_i)=\sum_i\sqrt{R-\bar c_i}$
with the value $\sqrt R$ at the sizes $m,m-1,2$.

If all sizes are at most $m$ they are at least two, since size one
would force $m,m,1$. The plane $\sum_i a_i=2m+1$ in the box
$[2,m]^3$ has precisely the permutations of $(m,m-1,2)$ as vertices,
as is seen by fixing two coordinates at bounds. Since $f$ is strictly
concave and $t_i=n/2-a_i$, the minimum is attained only at those
vertices. If some size exceeds $m$, then $\sum_i t_i\ge n/2+1$.
The function $\varepsilon(t)=t-f(t)$ is positive and decreasing,
with $\varepsilon(1/2)<1/2$. Thus
\[
 \sum_i f(t_i)\ge n/2+1-3\varepsilon(1/2)>n/2-\varepsilon(1/2)
     >\sqrt R ,
\]
where the last comparison uses the three sizes $m,m-1,2$.
Hence equality in \eqref{eq:rootcut} outside the original block
pattern requires exactly those sizes and three arcs.

\smhead{Equality and the jump.}
Here $q'_i=q_i$. Equality requires the interior masses $p_i$ to
maximize $Q$, so the three derivatives $4q_i l_i$ are equal and
positive since some $l_i>0$.
Conversely $l_i$ proportional to $1/q_i$ gives a maximum at these
masses by concavity. Scaling to $C=1$ determines the distances
uniquely and gives $E=R$.

Every site occurs at least twice. Any choice of singleton therefore
costs at least $b_*$. To see that this suffices, note that
$q_2\ge3q_1$ since $H-2xz=6m^2-10m+1$. Thus
$l_1\ge3l_2\ge3l_3$, giving
$2(l_2+l_3)\le l_1+l_2\le1$. Also $\sum l_i\ge C=1$,
so $l_1\ge1/2$. Use as singleton the occurrence of site 3 adjacent
to site 1. One block is all site 1, the other consists of site 2
and the remaining occurrence of site 3. Every internal distance
is at most $1/2$. Across the blocks both the distance and $a_*$
lie in $[1/2,1]$. Errors involving the singleton are at most
$b_*>1/2$ since all distances lie in $[0,1]$. Equation~\eqref{eq:three}
now gives \eqref{eq:jump}.
\end{proof}

If $m^2t\to\lambda\in(\lambda_*,\infty)$, then $t<g_m$ eventually.
By \eqref{eq:jump} and \eqref{eq:phi},
$m\widehat M_m(t)\to\sqrt\lambda<\Phi(\lambda)$.
If $m^2t\to\infty$ and $mt\to0$, then $\widehat M_m(t)=B_m(t)=o(mt)$
eventually. In both regimes the improved leading constant requires
at least four sites.

\subsection{The second jump}

After the first change there is a whole interval on which more
multiplicities become possible but the worst error stays constant.
A second jump occurs when no class is large enough to fill a long arc.

\begin{prop}\label{prop:jump2}
Let $m\ge5$, $T=m(m+1)-2$, and put
\begin{equation}\label{eq:sigma}
 r=\frac{(m-4)^2}{4m(m-2)},\qquad R=T+r,\qquad
 \sigma_m=L_m-R=\frac{2m^2-3m-8}{2m(m-2)(m+1)}\sim\frac1m .
\end{equation}
Then
\begin{equation}\label{eq:jump2}
 \widehat M_m(t)=b_*\quad(g_m\le t<\sigma_m),\qquad
 \widehat M_m(\sigma_m)=a_* .
\end{equation}
A list on at most three sites with $\delta<\sigma_m$ uses exactly three.
Up to rotation, reversal and relabelling, its possible orders are exactly three arcs
of sizes $m,m-j,j+1$ for integers $0\le j\le(m-1)/2$.
The smallest deficit for each such order is
\begin{equation}\label{eq:orders}
 g_{m,j}=t_0-\frac{(m-2+(m-1)/z)^2}{4(m^2-(m-1)/z)},
 \qquad z=(m-j)(j+1)-1 .
\end{equation}
These values increase strictly with $j$, starting at $0,g_m$.
For each fixed $j$, $m g_{m,j}\to j/(2j+2)$.
\end{prop}

\begin{proof}
Use the cut test \eqref{eq:rootcut} with $R$ now as in
\eqref{eq:sigma}. As before $T<R<L_m$, so two sites are excluded
for $E\ge R$. In the notation of Proposition~\ref{prop:second},
$\tau=1/4-r$. There are two useful comparisons at the \emph{same}
value of $R$. In the table $N=2m^2-m-4$ and
$q_i=\sqrt{1-c_i/R}$. Using $4m(m-2)R=N^2$ gives
\[
\begin{array}{c|ccc|ccc}
 &c_1&c_2&c_3&Nq_1&Nq_2&Nq_3\\ \hline
 \mathrm{I}& T-2&T-2&6m-8&3m-4&3m-4&2m^2-7m+4\\
 \mathrm{II}& T&T-2&4m-6&m-4&3m-4&2m^2-5m+4
\end{array}
\]
In each row the $q_i$ are positive and sum to one. Thus each has
maximum $R$ with unique distances as in Proposition~\ref{prop:second}.

\smhead{Which orders can reach $R$?}
If all sizes are at most $m-1$, each is at least three. The same
strict concavity argument on $[3,m-1]^3$ gives row I as the only
equality case, with three arcs of sizes $m-1,m-1,3$.

If any size exceeds $m$, then $\sum t_i\ge n/2+1$ and the two smaller classes
have $t_i\ge3/2$. Since $\varepsilon(1/2)<1/2$ and
$\varepsilon(3/2)=\tau/(3/2+f(3/2))<1/4$, the radical sum exceeds
$n/2>\sqrt R$.

It remains to consider a class of size $m$. For sizes $m,m,1$,
any non-arc gives strict inequality in the cut test by comparison
with row II. Otherwise the two smaller sizes lie in $[2,m-1]$ and
sum to $m+1$. Their contribution to $\sum f(t_i)$ is minimized at
$m-1,2$. A non-arc increases the radical sum by at least
\[
 \sqrt{f(m-3/2)^2+2}-f(m-3/2),
\]
since $\sqrt{u^2+2}-u$ decreases strictly and all $t_i\le m-3/2$.
Together these bounds give row II. Equality permits just one extra
run, in the class with $t_i=m-3/2$. Thus the size-two class splits
into singletons separating the arcs of sizes $m,m-1$.

\smhead{Attainability of the orders.}
On arcs of sizes $m,m-j,j+1$ the pair counts are
$x=m(m-j)-1$, $y=m(j+1)-1$ and $z$ as in \eqref{eq:orders}.
They satisfy
\[
 x\ge y\ge z,\qquad x+y=T,\quad xy=m^2z-m+1,\quad
 Tz-xy=(m-2)z+m-1>0.
\]
Thus the three positive $q_i$ of Proposition~\ref{prop:second},
computed with these pair counts, give the maximum
\[
 \frac{(xy+Tz)^2}{4xyz}=T+\frac{(Tz-xy)^2}{4xyz}
   > T+\frac{(m-2)^2}{4m^2}>R .
\]
The last inequality is $(m-2)^3>m(m-4)^2$. This proves
\eqref{eq:orders}. The integer values of $z$ increase strictly
with $j$, so the deficits do too. Substitution of
$z=(j+1)m+O(1)$ gives the stated limit.

\smhead{Why the error stays constant.}
Suppose $E\ge R$ with a class of size $m$ and $j\ge1$.
It is an arc, even in row II. Moving the other two classes
to single arcs can only increase $E$ since all $l_i\ge0$.
We show $u=d_{23}<1/2$. Set $F=x d_{12}+y d_{13}$ and
$D=\sqrt{1-4xyu/T^2}$, real since $4xy\le T^2$ and $u\le1$.
Testing masses $1-v,vx/T,vy/T$ gives
\[
 4v(1-v)F/T+(1-D^2)v^2\le1 .
\]
Take $v=1/(1+D)$ if $D>0$. At $D=0$ cancel $1-v$ first and
let $v\uparrow1$. In both cases $E\le F+zu\le T(1+D)/2+zu$.
Since $z\le(m+1)^2/4-1$, we have $T-2z\ge(m^2-1)/2>0$.
We may therefore square $TD/2<T/2+r-zu$. The upper bound is
less than $R$ exactly when
\[
 P(u)=(r-zu)^2+Tr-((m-2)z+m-1)u>0 .
\]
But $z\ge2m-3$ implies $P'(1/2)=z(z-2r-m+2)-(m-1)>0$ and
\[
 4P(1/2)=z(z-2m+4-4r)-2(m-1)+4Tr+4r^2
 \ge -1+4r(m^2-m+1)+4r^2>0 .
\]
The product in $z$ increases for $z\ge2m-3$, and
$4r=(1-4/m)(1-2/(m-2))$ increases from $1/15$.
Convexity of $P$ rules out $u\ge1/2$. Thus $l_1+u=\sum_i l_i\ge1$
gives $l_1>1/2$. Aligning the $m$-arc gives error at most $b_*$,
and every singleton costs at least $b_*$ since its site repeats.
This includes row II. For $j=0$, \eqref{eq:three} gives error
strictly below $b_*$ since $\sigma_m<t_0$.

\smhead{Why the error jumps.}
Only row I remains. Every class has size less than $m$, so each
long arc meets at least two of the three classes. Some class meets
both arcs, giving a zero distance at cost $a_*$ for every shift.
Put $u=q_1/(1-q_1)=(3m-4)/(2m(m-2))$. The row I mass calculation gives
$d_{12}=1-u^2$ and $d_{13}=d_{23}=(1+u)/2$. Since
$u_*\le u\le1/2$, all three are at most $a_*$. Thus the error
is exactly $a_*$, proving \eqref{eq:jump2}.
\end{proof}

\subsection{The complete three-site law}

To exceed $a_*$, every rotation must put a long distance \emph{inside} a block.

\begin{theorem}\label{th:allthree}
Let $m\ge5$ and write
\[
    J(u)=(2m-2)u-(m^2-m-2)u^2,\qquad
    t_1=3b_*,\qquad t_2=t_0+2 .
\]
Taking the supremum over all metric spaces and all normalized
lists on at most three sites, we have
\begin{equation}\label{eq:allthree}
 \widehat M_m(t)=
 \begin{cases}
 B_m(t) & 0\le t<g_m,\\
 b_* & g_m\le t<\sigma_m,\\
 a_* & \sigma_m\le t\le t_1,\\
 1-u^2,\quad J(u)=t_2-t,\quad 0\le u\le u_* & t_1<t<t_2,\\
 1 & t\ge t_2 .
 \end{cases}
\end{equation}
Every value is attained in the plane.
\end{theorem}

\begin{proof}
The earlier propositions give the formula through $\sigma_m$.
Recall $T=m(m+1)-2$. For $0\le u<u_*$ write $D=1-u^2>a_*$.
We prove
\begin{equation}\label{eq:largepair}
 \Delta\ge D\quad\Longrightarrow\quad E\le T-2+J(u),
\end{equation}
with equality attainable at $\Delta=D$. To see why this suffices,
note that $J(0)=0$, $J(u_*)=t_2-t_1$ and $J'(u)\ge J'(u_*)=m$.
Since $L_m=T+t_0$, an error $\Delta=1-u^2>a_*$ requires
$\delta\ge t_2-J(u)>t_1$. Thus the plateau lasts through $t_1$.
For $t_1<t<t_2$, the smallest feasible $u$ is the unique root
of $J(u)=t_2-t$, giving the largest error. At $t_2$, $u=0$
attains the universal bound one.

\smhead{An order forcing a large error.}
Take the cyclic list
\[
                 A^{m-1}\ B\ C^2\ B^{m-1}
\]
with $d_{AB}=D$, $d_{AC}=d_{BC}=(1+u)/2$. These planar distances
have capacity one by Section~\ref{sec:three}. Every arc of length
$m$ meeting $A$ also meets $B$, since both ends of the $A$ run
are flanked by $B$. Removing one singleton leaves at least one $A$,
so every shift costs at least $D$. All distances and template entries
lie in $[0,D]$ since $(1+u)/2\le D$. Thus $\Delta=D$. The cuts
$T-2,T-2,4m-4$ give $E=T-2+J(u)$.

\smhead{Large pairs.}
Assume $\Delta\ge D$. Call a pair large if its distance is at least $D$.
Errors against $a_*,b_*$ are at most $a_*$, so every shift puts a
large pair inside a block. A site with cut $T$ fills an arc of size
$m$ or $m+1$. Align it, making an endpoint the singleton in the
latter case. No internal large pair then meets this site. All cuts
are even since $n$ is odd. Thus two sites give $E\le T-2$.
Three large pairs would give $Q\ge4D/3>1$ at equal masses.

Suppose $AB$ and $AC$ are large. Then $c_A\le T-2$.
The test with class masses $1-v,v/2,v/2$ gives
$4v(1-v)D+v^2 d_{BC}\le1$. Taking $v=1/(2D)\in[1/2,1)$ gives
$d_{BC}\le4D(1-D)$. Since $2l_A+d_{BC}=d_{AB}+d_{AC}\le2$,
\[
 E\le T-2+(T+2)d_{BC}/2\le T-2+2m(m+1)u^2
       \le T-2+J(u),
\]
where $J(u)-2m(m+1)u^2\ge u(m-2)/2$ by $u\le u_*$.

\smhead{One large pair.}
If only $AB$ is large, it occurs inside a long arc at every shift.
Thus neither cut is $T$ and $\Delta=d_{AB}$. Raising $D$ to $d_{AB}$
can only decrease $J(u)$. Write the multiplicities and cut losses as
\[
 \begin{gathered}
  a=m-p,\qquad b=m-q,\qquad c=p+q+1,\\
  P=T-2-c_A\ge0,\qquad Q=T-2-c_B\ge0 .
 \end{gathered}
\]
Even for negative $p$ or $q$ we have $P\ge p(p+1)-2$, improved to
$P\ge p(p+1)$ if $A$ is not an arc, and likewise for $Q$.

Let $\alpha=l_A,\ \beta=l_B,\ w=l_C$. Then $\alpha+\beta=D$.
Since $AB$ is strictly longest, $\alpha,\beta>w\ge0$.
Maximizing over the three masses gives
\[
  1=D+\frac{w^2}{w+\alpha\beta/D},\qquad
  w\le\frac{u(1+u)}2,\qquad
  w\le u^2+u\sqrt{\alpha\beta/D}.
\]
Indeed the maximizing masses for positive arms are
$(1-q_i)/2$ with $q_i$ proportional to $1/l_i$, so the maximum is
$\sum l_i-1/\sum(1/l_i)$. At $w=0$ we have $w+\alpha\beta/D>0$
and equal masses on $A,B$ attain the upper bound
$\sum l_i=D$. Solve $w^2=u^2(w+\alpha\beta/D)$ using
$\alpha\beta/D\le D/4$ for the first bound and
$\sqrt{x+y}\le\sqrt x+\sqrt y$ for the second.

Since $E=(T-2)D-P\alpha-Q\beta+c_C w$, \eqref{eq:largepair}
amounts to
\begin{equation}\label{eq:pay}
        c_C w\le 2(m-1)u(1+u)+P\alpha+Q\beta .
\end{equation}
This holds if $u=0$, since $w=0$, or if $c\le2$, since $c_C\le4m-4$.
Otherwise $3\le c\le2m-1$, $c_C\le2(m-1)c$ and $2(m-1)u<1$.
Put $h=1-(c-1)u>0$. Using the second bound on $w$ and
$P\alpha+Q\beta\ge0$, it suffices to have
\[
 c\sqrt{\alpha\beta/D}\le h+P\alpha+Q\beta .
\]
The right side is $(h/D+P)\alpha+(h/D+Q)\beta$.
By the arithmetic--geometric mean inequality it is enough that
\begin{equation}\label{eq:integercheck}
                 4(h+DP)(h+DQ)\ge c^2D .
\end{equation}

\smhead{The integer check.}
If $p\le0$, then $q\ge c-1$, $c\le m$, $h\ge1/2$ and
$Q\ge c(c-1)-2$. The left side of \eqref{eq:integercheck} is
at least $1+2D(c(c-1)-2)$. Subtracting $c^2D$ leaves $1-D\ge0$
at $c=3$ and a positive quantity for $c\ge4$. The case $q\le0$
is symmetric.

Now take $p,q\ge1$. The classes $A,B$ cannot both be arcs.
If they were, we could extend $A$ to length $m$ inside the complement of $B$,
an arc of length $m+1+q$. Take a neighbour of this extended arc
as singleton. One block misses $B$ and the other misses $A$.
Relabel so $B$ is not an arc. Thus $Q\ge q(q+1)$. If $p\ge2$,
use $P\ge p^2$, $D(q+1)\ge q$ (since $q+1\le m$) and $c\le2pq$ to get
\eqref{eq:integercheck}.

Finally let $p=1$, so $c=q+2$. Since $h\ge Dh$, it suffices to show
$4h(h+q(q+1))\ge(q+2)^2$. For $q=1$ use $h\ge5/6$ since $m\ge5$.
For $q\ge2$ use $m\ge q+1$ to obtain $h\ge(q+3)/(2(q+2))$.
With this lower value of $h$, the difference multiplied by
$(q+2)^2$ is
\[
            s^4+12s^3+47s^2+62s+9,\qquad s=q-2 .
\]
This proves \eqref{eq:integercheck}, hence \eqref{eq:largepair}
and the theorem.
\end{proof}

\smhead{Two steps on the scale $1/m$.}
For fixed $\alpha\ge0$, Theorem~\ref{th:allthree} gives
\[
 \lim_{m\to\infty}\widehat M_m(\alpha/m)=
 \begin{cases}
 0 & 0\le\alpha<1/4,\\
 1/2 & 1/4\le\alpha<1,\\
 1 & \alpha\ge1 .
 \end{cases}
\]
Indeed \eqref{eq:second} and \eqref{eq:sigma} give
$mg_m=1/4-5/(16m)+O(m^{-2})$ and
$m\sigma_m=1-1/(2m)+O(m^{-2})$, so the two boundary values
belong to the higher steps. For fixed $\alpha$, $\alpha/m<t_1$
eventually. In particular, for the unrestricted
problem, $a_*\le M_m(t)\le1$ whenever $m\ge5$ and $mt\ge1$,
since $\sigma_m<1/m$. Thus a deficit of $1/m$ already permits
an error tending to one.

\section{Sharp tests for a prescribed split}\label{sec:sharp}

A uniform bound on the angle along an entire edge has an exact threshold. The sharpness assertion here concerns $\bal$ for the prescribed split. It does not limit the freedom to choose a different split.

\begin{theorem}\label{th:angle}
Fix $m\ge2$ and $0\le\theta\le\pi$. For every boundary-ordered polygon and every split, suppose the angle subtended by $[u,v]$ is at most $\theta$ on the open far edges wherever it is defined. This premise guarantees $\bal\ge0$ for all such splits if and only if
\begin{equation}\label{eq:cos}
       \cos\theta\ge c_m:=
       1-\frac{2m^2+m-1}{2((1+\beta)m^2+\beta^2(m-1))}.
\end{equation}
The same equivalence holds with $\G$ in place of $\bal$. In particular the best angle independent of $m$ is $\pi/3$.
\end{theorem}
\begin{proof}
Keep $\beta$ in \eqref{eq:inside}. For the sign $(P-Q)\cdot T\ge0$ the coefficients $ma-\beta w_i$ and $mb-\beta w_i$ are nonnegative and sum to at most $m^2-w_i$. For the other sign put
\[
   A=ma+\beta w_i,\quad B=mb+\beta w_i,\quad C=m^2-w_i .
\]
To make $|A P-B Q|\le C$ it suffices that
\[
 P\cdot Q\ge1-\frac{C^2-(A-B)^2}{2AB}
         =1-\frac{2m^2+w_i}{2((1+\beta)m^2+\beta^2 w_i)} .
\]
The last expression decreases with $w_i$ since $1+\beta-2\beta^2\ge0$. Its maximum is at $w_i=m-1$. This proves sufficiency. The right side of \eqref{eq:cos} is less than $1/2$ and tends to $1/2$.

For necessity suppose $\cos\theta<c_m$ and set $c=\max(\cos\theta,0)<c_m$. Choose unit vectors $P,Q$ with $P\cdot Q=c$. Take the above coefficients for $a=m-1$, $b=1$ and put
\[
 u=-P,\quad v=-Q,\quad R=A P-B Q,\quad y=0,\quad x=tR,
 \qquad 0<t<\frac{2(|R|-C)}{B|R|}.
\]
This is possible since $|R|>C$. Use $m-1$ copies of $x$, one $y$, and a cap consisting of $u$ followed by $m$ copies of $v$. The four successive turns of $v,x,y,u$ have determinants of a common sign, with absolute values $tA,tB,1,1+t(A-B)$ times $|\det(P,Q)|$ in some order. Thus the list is in boundary order.

At $sR$ for $s\ge0$ the two radial vectors have dot product $c+h$ where $h=s(A-B)(1+c)+s^2|R|^2\ge0$. Their product of lengths is at most $1+h$ by the arithmetic mean of the squares. The cosine is therefore at least $c$. Also $H(x)>0=H(y)$ since $R\cdot(P-Q)=(A+B)(1-c)>0$. All unequal far pairs cross the partition. Both path estimates are exact and
\[
 \bal=\G=Ct|R|+A(1-|P+tR|)-B(1-|Q+tR|).
\]
Using $|P+tR|\ge1+tP\cdot R$ and $|Q+tR|\le1+t Q\cdot R+t^2|R|^2/2$ gives $\bal\le t|R|(C-|R|)+Bt^2|R|^2/2<0$.
\end{proof}

\smhead{Which points must be tested?}
For each $m\ge3$ take $u=(1,0)$, $v=(0,0)$ and $z=(-2\varepsilon,3\varepsilon)$, with $\varepsilon>0$ small. The cap consists of $m$ copies of $u$ and one $v$. The far block consists of $z$ followed by $m-1$ copies of $z+\varepsilon^2(u-z)$. This is a boundary traversal of a triangle. We have $S\to2$, $D\to m(m+1)$, so the surplus in \eqref{eq:hard} tends to $m(m-1)>0$. Along the far block the angle tends uniformly to $\arccos(2/\sqrt{13})$, about $56.31^\circ$. Lemma~\ref{lem:sixty} applies. The integrand $1-2s^2-2\beta s$ above is strictly negative in the limit even at $\beta=2/3$, so neither that earlier integral nor the weaker one in (27) certifies this split.

In the other direction, no positive angle at the \emph{vertices alone} suffices, even for strictly convex members of $\poly$. Fix $1\le a<m$, put $b=m-a$, and take $h=\varepsilon^2$, $A=1+2\varepsilon$. On the upper arc $y=h(1+A^2-x^2)$ take $a$ distinct abscissas in $[-A,-1-\varepsilon]$ and $b$ in $[1+\varepsilon,A]$, including both outer endpoints, in increasing order. On the lower arc $y=h(x^2-1)$ take $a$ distinct points with abscissas in $[1-\varepsilon,1]$, then the point of abscissa zero, then $b$ with abscissas in $[-1,-1+\varepsilon]$, in decreasing order including $1,-1$. The lower connectors have slopes $\pm\varepsilon/2$ in increasing abscissa order, steeper in absolute value than $2hA$. Strict convexity follows from the opposite curvatures of the two arcs and these endpoint slopes.

Each upper vertex sees the cap endpoints $(\pm1,0)$ at an acute angle of tangent $2y/(x^2+y^2-1)<2\varepsilon$. In the limit the multiplicities at $-1,0,1$ are $m,1,m$, giving $S=4$, $D=2m(m+1)$ and $F_u=F_v=1-m$. The surplus in \eqref{eq:hard} tends to $2m(m-1)>0$. These strict inequalities persist for small $\varepsilon$, while an interior point on the long far edge sees an angle tending to $\pi$.
\subsection{Optimal depth and the gain beyond it}

As in Lemma~\ref{lem:radial}, let $W$ be any strip width covering the
far vertices and the two cap endpoints, separated by a cut. No
assumption on the other cap vertices or on $\poly$ is needed beyond
boundary order.

\begin{theorem}\label{th:depth}
For fixed $m\ge2$ and $K\ge0$, the condition $X\ge KW$ guarantees
$\bal\ge0$ for every such split if and only if $K\ge K_m$, where
$K_2$ is given in \eqref{eq:k2} and
\[
 K_m=\frac{1+r_m\sqrt{2-r_m^2}}{1-r_m^2}\qquad(m\ge3).
\]
More precisely, for $K\ge K_m$ the best coefficient of
$\sum_i w_i\ell_i$ in a lower bound on $\bal$ is
\begin{equation}\label{eq:profile}
 \Lambda_m(\rho(K)-r_m),\qquad
 \rho(K)=\min_{0\le t\le1}
 \frac{\sqrt{K^2+t^2}-1}{\sqrt{K^2+(1-t)^2}} .
\end{equation}
All assertions apply also to $\G$. For $K\ge1$,
$\rho(K)=(K-1)/\sqrt{K^2+1}$. The best threshold independent of $m$
is $(4+\sqrt7)/3$. At or above it the best coefficient independent of
$m$ is $2\rho(K)-1$.
\end{theorem}
\begin{proof}
For $K\ge1$ the minimum is at zero. For $m\ge3$, solving
$\rho(K)=r_m$ gives $K_m$. If $K\ge K_m$ the two distances to the
ends of the cut lie between $X$ and $\sqrt{X^2+W^2}$, and
$X-W\ge\rho(K)\sqrt{X^2+W^2}$. The same inequality applies to
any pair of points on the cut. For $m=2$, $K_2\le K<1$, testing the
two ends in the pentagon estimate after Lemma~\ref{lem:height} gives
$\rho(K)\ge-1/5$. To verify \eqref{eq:clip} here, write
$L=|u'-v'|>0$. The two absolute vertical offsets from $z$ sum to
at least $L$. Reduce them to $tL,(1-t)L$ and reduce $X$ to $KL$.
Both reductions decrease the left side because $\rho(K)<0$, and
\eqref{eq:profile} gives the claim. Coincident sites need no estimate.
Apply Lemma~\ref{lem:radial}. If $X=W=0$ the far vertices all coincide.

To see sharpness take $W=1$, $v=f_1=(0,0)$, $u=(0,1)$,
$f_2=\cdots=f_m=z=(K,1-t)$ and place the remaining cap vertices at
$v$. Choose $t$ minimizing \eqref{eq:profile}, with $t\le1/2$.
Indeed, comparing $t$ with $1-t$ for $t\ge1/2$ reduces to
$(U-V)(U+V-1)\ge0$ for $U=|z-u|$, $V=|z-v|$.
Thus $H(z)\le0<H(f_1)$ and all unequal pairs of far points cross the
partition. Only the first edge moves, and
\begin{equation}\label{eq:triangle-test}
 \frac{\bal}{(m-1)V}=\frac{\G}{(m-1)V}
             =\Lambda_m\left(\frac{U-1}{V}-r_m\right).
\end{equation}
This proves optimality. For $K<K_m$ use the same construction with
$t=0$ if $m\ge3$. If $m=2$ use $t=r/(1+2r)$ from \eqref{eq:k2}.
At $K=K_2$ one has $U+V/5=1$, by equality in the two Cauchy--Schwarz
estimates. The sum decreases strictly at smaller $K$, proving failure,
including at $K=0$ by the same formula. Taking $m\to\infty$ proves
the uniform assertions, since $r_m\uparrow1/2$ and $\Lambda_m\downarrow2$.
\end{proof}

\newpage
\section{The graph tensor consequence}\label{sec:spectral}

For a graph $G$ and integer $q\ge2$, the graph tensor is the product of copies of the $q$-dimensional identity tensor, one on each edge, grouping the incident indices at each vertex. Write $\tau_k(G)$ for the logarithm to base $q$ of its asymptotic rank over $k$. Strassen duality and multiplicativity give the maximum of the sum of the wire prices on the edges, as in \cite[(18)]{tomar}.

\begin{cor}\label{cor:tensor}
Assume the price calculus, geodesic extension and curvature results (H1), (H5), (H6) of \cite[\S2.3]{tomar}, the scalar-extension input (H3) for finite fields, and the rectangular matrix multiplication lower bound in (H13) of \cite[\S8.1]{tomar}. Then over every such field $k$,
\[
      \tau_k(\overline{C_{2m+1}})=L_m=\frac{(n-3)(n+2)^2}{4(n+1)} .
\]
\end{cor}
\begin{proof}
For a spectral point normalized on the whole vertex set, the wire prices are distances in a CAT(0) space after identification of zero distances, by \cite[Section~2.2, Corollary~3.4 and Theorem~4.3]{euclidean}. Zhou's quadratic mass inequality \cite[Lemma~5.1]{zhou}, in the form of \cite[Theorem 8.3 and Appendix C]{tomar}, gives $C(d)\le1$. Apply Theorem~\ref{th:main}.

For the reverse bound group the two consecutive $m$-blocks and the singleton into three parties. Ignoring internal wires leaves cross counts $x=m^2-1$, $y=z=m-1$. Grouping can only reduce rank. Since $1/x,1/y,1/z$ satisfy all strict triangle inequalities, the rectangular lower bound from \cite{matrix} in the precise form of \cite[p.~23, (H13)]{tomar} gives $(xy+yz+zx)^2/(4xyz)=L_m$. This is the attaining partition of \cite[Lemma~8.9 and Proposition~8.10]{tomar}.
\end{proof}

\section{Verification and attribution}\label{sec:verification}

Tomar \cite{tomar} introduced the score and collapse strategy, stated
the two inequalities in (27) without proof, gave the attaining partition
and proposed the reduction through polygonal majorization. An earlier
AI-assisted stage of this project \cite{input} developed the clipped
collapse and mixture argument and the sufficient angle near
$42.94^\circ$. Its Lean file contains the local $60^\circ$ calculation.
The new split argument uses the determinant estimate on triples,
the position of the median peak and Lemma~\ref{lem:radial}.

The proofs use Lean 4.24.0 and Mathlib \texttt{f897ebcf72cd}.
The majorization code adapts Tomar's Apache-licensed ancillary files
at \texttt{9f03cecf86ec}.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Result & File & Declaration (final component)\\ \midrule
Nonnegative split &\texttt{OddComplements}&\texttt{split\_all}\\
CAT(0) witness &\texttt{Full}&\texttt{cat0\_witness}\\
Triangle comparison &\texttt{Full}&\texttt{comparison\_odd\_complement}\\
Equality and measures &\texttt{Rigidity}&\texttt{cat0\_rigidity}\\
Attainment &\texttt{RigidityExample}&\texttt{euclidean\_attainment}\\
Prescribed angle &\texttt{SharpSplit}&\texttt{sharp\_prescribed\_split}\\
Depth threshold at each size &\texttt{FixedDepth}&\texttt{fixed\_depth}\\
Uniform depth coefficient &\texttt{SharpDepth}&\texttt{sharp\_depth}\\
Two mass comparisons &\texttt{Stability}&\texttt{short\_transfer}, \texttt{long\_transfer}\\
Three-block formula \eqref{eq:three} &\texttt{ExactBlocks}&\texttt{exact\_blocks}\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\smhead{Scope of the formal proofs.}
Lean proves existence with $\G\ge0$ by separate estimates for short
and long blocks. The uniform proof of \eqref{eq:positive}, the Crofton
and integral translations, the examples distinguishing angle tests,
the size-dependent coefficient in \eqref{eq:profile}, Theorems~\ref{th:stability}
and~\ref{th:shape} and all of Section~\ref{sec:sites} are hand proofs.
The two mass comparisons assume a homogeneous quadratic bound. For
\eqref{eq:three}, Lean derives that bound from normalization, minimizes
over cyclic shifts and constructs planar examples at every deficit
budget. The conditional tensor application is outside the build.

Lemma~\ref{lem:radial} uses boundary order for two diagonal intersections.
The separate uniform depth estimate \texttt{Balanced.Deep.strip\_bound}
allows the far points in any order under its stated strip hypotheses.

\smhead{Computational checks.}
The accompanying programs check the eight quartics in
\eqref{eq:directional} with rational arithmetic and the finite
estimates in Lemma~\ref{lem:local}. For the four-site construction
they solve the mass optimization again using the realized distances
and compare the resulting entries with \eqref{eq:shape}. For
Section~\ref{sec:sites} they test all orders on three distinct sites
other than the $m,m,1$ arcs for $3\le m\le6$, modulo renaming sites.
The programs and the proof guide distinguish exact calculations
from numerical tests.

\smhead{AI disclosure.}
This manuscript is primarily AI-generated. AI systems developed, wrote
and internally reviewed the new arguments and formalizations. No external
peer review is claimed.

\smhead{Manuscript sources.}
Mack Grenfell licenses the manuscript sources under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
This grant excludes code and third-party material.

\end{document}